\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,amsfonts,amsthm}
\usepackage{enumerate}
\usepackage[mathscr]{eucal}
\usepackage{graphicx}
\usepackage{ifpdf}
\ifpdf
\usepackage[pdftex,bookmarksnumbered,bookmarksopen,colorlinks,citecolor=blue,linkcolor=blue]{hyperref}
\else
\usepackage[dvipdfm,bookmarksnumbered,bookmarksopen,colorlinks,citecolor=blue,linkcolor=blue]{hyperref}
\fi
\hypersetup{pdftitle={Radial Fourier multipliers in the plane},
 pdfsubject={Harmonic analysis and the wave equation},
 pdfkeywords={Radial multipliers, circular means, cone decoupling},
 urlcolor=black}

\allowdisplaybreaks

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem*{thma}{Theorem A}
\newtheorem*{thmb}{Theorem B}
\newtheorem*{thmc}{Theorem C}
\theoremstyle{definition}

\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\def\R{{\mathbb R}}
\def\Z{{\mathbb Z}}
\def\F{{\mathcal F}}
\def\Pp{{\mathcal P}}
\def\HH{{\mathcal H}}
\def\LL{{\mathcal L}}
\def\VV{{\mathcal V}}
\def\EE{{\mathcal E}}
\def\wh{\widehat}
\def\wt{\widetilde}
\def\Coi{{C^\infty_0}}
\def\dist{\operatorname{dist}}
\def\supp{\operatorname{supp}}
\def\inn#1#2{\langle#1,#2\rangle}
\def\lc{\lesssim}
\def\gc{\gtrsim}
\def\eps{\varepsilon}
\def\del{\delta}
\def\lam{\lambda}
\def\sig{\sigma}
\def\kap{\kappa}
\def\om{\omega}
\def\tht{\theta}
\def\ga{\gamma}
\def\dd{\,\mathrm d}
\def\ind{{\bf1}}
\def\pc{p_0}
\newcommand{\Be}{\begin{equation}}
\newcommand{\Ee}{\end{equation}}

\begin{document}
\title[Radial Fourier multipliers in the plane]{Radial Fourier multipliers in the plane}
\author[]{Xudong Lai}
\address{Xudong Lai:
Institute for Advanced Study in Mathematics\\
Harbin Institute of Technology\\
Harbin
150001\\
China;
Zhengzhou Advanced Research Institute\\
Harbin Institute of Technology\\
Zhengzhou
450000\\
China}

\email{xudonglai@hit.edu.cn\ xudonglai@mail.bnu.edu.cn}
\date{December 17, 2026}

\begin{abstract}
Let $1<p<4/3$. We show that, for a radial Fourier multiplier
supported in a fixed annulus in $\R^2$, the multiplier norm on $L_p$
is equivalent to the $L_p$ norm of its convolution kernel.
For a general bounded radial symbol, the dilates of any one
nonzero Schwartz function suffice to test boundedness.
We also obtain the corresponding tests for $L_p$ to $L_{p,q}$
estimates, including weak type $(p,p)$.
We first prove an estimate for sums of translates of circular
measures with arbitrary coefficients. The local estimate is obtained
by iterating a density decomposition in coordinates adapted to the
cone. To pass from local estimates to the full sum, we count pairs
of parameters together with their directions of contact. We use
different counting arguments for comparable and widely separated
radii.
\end{abstract}
\maketitle

\section{Introduction and main results}\label{s:intro}

The purpose of this paper is to characterize the radial Fourier
multipliers on $L_p(\R^2)$ for $1<p<4/3$. We use the normalization
\[
 \wh f(\xi)=\int_{\R^2} f(x)e^{-2\pi i\inn{x}{\xi}}\dd x,\qquad
 T_m f=\F^{-1}[m\wh f].
\]
If $m$ is supported in a fixed annulus and $T_m$ is bounded on
$L_p$, then $K=\F^{-1}m$ belongs to $L_p$. Indeed, we need only
apply $T_m$ to a Schwartz function whose Fourier transform is one
on a neighborhood of the annulus. Our first result gives the
converse for radial multipliers in the plane.

\begin{thma}
Suppose that $0<a<b<\infty$, $1<p<4/3$ and $K\in L_p(\R^2)$ is
radial with $\supp\wh K\subset\{\xi:a\le|\xi|\le b\}$. Then
\Be\label{e:fixed}
 \|K*f\|_{L_p(\R^2)}\le C_{p,a,b}
              \|K\|_{L_p(\R^2)}\|f\|_{L_p(\R^2)} .
\Ee
Here $f$ is any function in $L_p(\R^2)$. The estimate fails at $p=4/3$, even for
radial Schwartz kernels with this Fourier support.
\end{thma}

We interpret the support condition in the sense of distributions.
In \eqref{e:fixed} the convolution is first defined for Schwartz
functions and then extended by continuity. The case $p=1$ follows
from Young's inequality.

Let $\eta$ be a fixed smooth radial function supported in
$\{1/2<|\xi|<2\}$ such that
$\sum_{k\in\Z}\eta(2^{-k}\xi)=1$ for $\xi\ne0$. One can obtain such
a function by dividing a nonnegative bump, positive on a closed
annulus of ratio two, by the sum of its dilates. Put
\[
 \mathcal B_p(m)=\sup_{k\in\Z}
       \|\F^{-1}[\eta\,m(2^k\cdot)]\|_{L_p(\R^2)} .
\]

\begin{thmb}
Let $1<p<4/3$ and let $m$ be a bounded measurable radial function
on $\R^2$. Then
\Be\label{e:global}
 \|T_m\|_{L_p(\R^2)\to L_p(\R^2)}\asymp_{p,\eta}\mathcal B_p(m).
\Ee
\end{thmb}

The same equivalence holds with the supremum taken over all
positive dilations. More generally, for any fixed nonzero
Schwartz function $g$ on $\R^2$,
\Be\label{e:alltests}
 \|T_m\|_{L_p\to L_p}\asymp_{p,g}
           \sup_{t>0}t^{2/p}\|T_m[g(t\,\cdot)]\|_p .
\Ee
Taking $g$ radial shows that the norm on the whole space is
comparable to the norm on its radial subspace. The estimates
\eqref{e:fixed} and \eqref{e:alltests} are the planar cases of
Conjectures III and IV of Seeger \cite{Seeger}.

For $m(\xi)=m_0(|\xi|)$ the criterion also has a one-dimensional
form. For any nonzero
$\varphi\in\Coi((0,\infty))$ let
\[
 \kappa_t(s)=\int_0^\infty\varphi(\rho)m_0(t\rho)e^{2\pi i s\rho}
                   \dd\rho,\qquad t>0 .
\]
Then
\Be\label{e:test}
 \|T_m\|_{L_p\to L_p}\asymp_{p,\varphi}
 \sup_{t>0}\left(\int_{\R}|\kappa_t(s)|^p
                          (1+|s|)^{1-p/2}\dd s\right)^{1/p}.
\Ee
We prove these variants in Section~\ref{s:one-dimensional}.
For $p\le q\le\infty$ we also characterize boundedness from
$L_p$ to the Lorentz space $L_{p,q}$. In this case the quantity
on the right of \eqref{e:test} is replaced by the supremum of
the $L_{p,q}$ norms of $(1+|s|)^{-1/2}\kappa_t(s)$ with respect
to $(1+|s|)\,ds$. See Theorem~\ref{t:lorentz} below.

The test in Theorem B measures the size of each dilated piece of
the kernel separately. Uniform boundedness of the individual
operators in Theorem A does not by itself give a bound for their
sum. We will use an estimate which also gives a gain for the part
of a radial kernel supported far from the origin.

Garrig\'os and Seeger \cite{GS} studied convolution on the subspace
of radial functions in the range $1<p<2d/(d+1)$. For general
functions, Heo, Nazarov and Seeger \cite{HNS,HNS2} obtained
characterizations in high dimensions by studying sums of spherical
measures. Their estimate for the measures applies when $d\ge4$ and
$1<p<2(d-1)/(d+1)$. Cladek \cite{Cl} used the product of a
function of the center and a function of the radius to study the
fixed annulus in dimensions three and four. Such products suffice
for \eqref{e:fixed}. The estimate for arbitrary coefficients below will be used
both for Theorem B and for singular measures of centers, including
measures on measurable graphs.

We state the estimate from which both theorems will follow.
Write $e(t)=\exp(2\pi it)$, $\xi=\rho\om$ with $\rho>0$ and
$\om\in S^1$, and put
\[
 P=(y,r)\in\R^2\times\R,\qquad
 \pi_\om P=r+\inn{y}{\om}.
\]
For $\chi\in\Coi((0,\infty))$ and $r\ge1$ define $F_P$ by
\Be\label{e:atom}
 \wh F_P(\rho\om)= (r/\rho)^{1/2}\chi(\rho)e(-\rho\pi_\om P).
\Ee
Denote by $\sig_r$ arc length measure on the circle of radius $r$
centered at the origin. In a multiplier on $\R^2$ we use $\chi$ also
for $\chi(|\cdot|)$.

\begin{thmc}
Let $1<p<4/3$. If $\Pp\subset\R^2\times[1,\infty)$ is a finite
$1$-separated set, then for all complex numbers $c_P$ we have
\Be\label{e:discrete}
 \left\|\sum_{P\in\Pp}c_P F_P\right\|_p^p
        \le C_{p,\chi}\sum_{P\in\Pp}r|c_P|^p .
\Ee
The same estimate holds with $F_P$ replaced by
$(\check\chi*\sig_r)(\,\cdot-y)$.
\end{thmc}

In particular, the constant in \eqref{e:discrete} is independent
of the number of radii and of their largest value. The continuous estimate for circular
measures in Problem 10 of \cite{Problems} follows in the plane
from Theorem C, as we explain in Sections~\ref{s:fixed} and
\ref{s:general}. By duality the
first assertion estimates samples of a solution of the wave equation.
For instance, integrating the dual inequality over translates of the
unit lattice gives, for $q>4$,
\[
 \int_1^\infty\int_{\R^2}
   |e(r|D|)P_\chi f(y)|^q\dd y\, r^{1-q/2}\dd r
      \lc_{q,\chi}\|f\|_q^q ,
\]
where $|D|$ has symbol $|\xi|$ and $P_\chi$ has symbol $\chi(|\xi|)$.
In this application replace the profile in \eqref{e:atom} by
$\rho^{1/2}\overline{\chi(\rho)}$. In fact the dual norm has weight $r^{1-q}$ and each sample
contributes a factor $r^{q/2}$. Their product gives $r^{1-q/2}$.

\subsection{Outline of the proof}
The estimate of Guth, Wang and Zhang \cite{GWZ} gives a bound at
$p_0=4/3$ for $L\le r<2L$ with a loss $C_\eps L^\eps$.
The difficulty is already present on a single such interval when
$L$ is arbitrarily large. We indicate how to separate the scales
on which this loss is allowed from those on which it is too large.

First fix a height of the coefficients and divide by this height.
As in \cite{HNS}, we sort the parameters according to their
density in balls. If the density is large, the union of the
corresponding annuli is small. For the remaining estimate at a
level $\lam$ we shall work on cubes whose sides are fixed powers
of the density and of $\lam$. Thus a loss of an arbitrarily small
power of the side is harmless. In these cubes a circle of sufficiently
large radius is described, in polar coordinates, by a translation
$t\mapsto t-\pi_\om P$. We decompose sums of such translates
successively on smaller arcs. At each step we keep an $L_2$ estimate
on cubes of side $D^2$ for arcs of length $D^{-1}$. The choice
$D^2$ makes the quadratic part of the phase difference bounded.
This gives rapid decay in the other two coordinates. It is important
in the plane, where the decay of the Fourier transform of arc length
measure is only of order $1/2$.

We have to combine these $L_2$ estimates without losing the
cancellation within a cube. For this purpose we analyze all the
children of a larger cube in the same Fourier coordinates. In each
part of the resulting plane we keep the contribution from one
child. The other contributions can be removed at a small cost in
$L_1$. The relevant count concerns the number of directions lost
by each parameter. Several circles may touch a given circle in the
same arc. Counting all pairs in this situation could be much more
expensive.

Two geometric estimates enter the argument. For parameters in a
common cube we use a matching estimate. We first apply cone
decoupling to tubes and then to boxes of greater transverse width. The argument is
related to the projection estimates of Gan, Guo, Guth, Harris,
Maldague and Wang \cite{GGGHMW} and to the work of Maldague and
Ortiz \cite{MO} on tangencies of well-spaced circles. We do not
impose a spacing condition at intermediate scales in the matching
estimate. For widely separated radii we record the tangent lines
of all the larger circles in a single list. Two entries of this list
give information on the projection of the smaller parameter at a
third direction. This argument allows us to sum over arbitrarily
many scales.

For the convenience of the reader we describe the organization.
Section~\ref{s:wave} states the two cone theorems we use and
establishes the changes of coordinates. Section~\ref{s:distribution}
reduces Theorem C to Proposition~\ref{p:distribution}.
Sections~\ref{s:flat} and \ref{s:iterate} give the local
decomposition. Sections~\ref{s:planes}--\ref{s:contact} give the
two counting estimates. They are used in
Sections~\ref{s:analysis} and \ref{s:glue} to sum the local
$L_2$ estimates. The proof of the distribution estimate is
completed in Section~\ref{s:combine}. The remaining sections
deal with the consequences for circular measures and radial
multipliers. We end with an application to the critical
Bochner--Riesz multiplier with a logarithmic factor.

Here and below $d\om$ denotes arc length on $S^1$ and
$p'=p/(p-1)$ for $1<p<\infty$. We write
$A\lc B$ if $A\le CB$, and $A\asymp B$ if in addition $B\lc A$.
Dependence on fixed smooth cutoffs is understood. Cubes are half
open and have sides parallel to the axes unless otherwise indicated.
The notation $\ell(Q)$ stands for the side of $Q$, and $cQ$ denotes
the concentric cube of side $c\ell(Q)$. We identify an angle with
its unit vector when no confusion is possible. The vector
$\om^\perp$ is obtained from $\om$ by a counterclockwise rotation
through $\pi/2$. Some further notations are listed below.

\subsection{Notation}
\leavevmode\par\nobreak\smallskip
\begingroup
\small
\renewcommand{\arraystretch}{1.0}
\noindent\begin{tabular*}{\textwidth}{@{\extracolsep{\fill}}lll@{}}
{\it Notation} & {\it Meaning} & {\it Reference}\\
$P=(y,r),\ \pi_\om P$ & Circle parameter and $r+y\cdot\om$ & Section~\ref{s:intro}\\
$S_L,\ U$ & Parameters with $r\in[L,2L)$ and density bound & \eqref{e:density}\\
$\lam,\ V,\ E$ & Level, dyadic bound for $U,\lam$, and $\lam^{2/3}$ & Section~\ref{s:distribution}\\
$\HH_Q(\phi,b)$ & Sum of one-dimensional translates in $Q$ & Section~\ref{s:flat}\\
$\LL_{D,\tht}$ & Linear coordinates for an arc of length $D^{-1}$ & \eqref{e:linear}\\
$b_i,\ m_i^*$ & Angular factor and the bound in the iteration & \eqref{e:cutoff}, \eqref{e:recursion}\\
$D_i,\ X_i,\ Z_i$ & Inverse arc length and sides for $L_2$, $L_1$ & \eqref{e:scales}\\
$\ga_\tht,\ \Pi_\tht$ & Light ray and projection onto its normal plane & Section~\ref{s:planes}\\
$H,\ R=H^s$ & Side in the matching estimate and auxiliary scale & Section~\ref{s:match}\\
$D(s),\ D_{\le v}$ & Density and maximum over coarser scales & \eqref{e:bootstrap}\\
$m_h(Q,\om)$ & Multiplicity of a scalar projection within $h$ & Section~\ref{s:contact}\\
$\mathscr R,\ g_P[h]$ & Polar Fourier inversion and a single summand & \eqref{e:polaratom}\\
$B_j(A,h),\ S_j(A,h)$ & Scaled derivative norms in $L_\infty$ and $L_2$ & Section~\ref{s:analysis}\\
$\VV,\ \beta_{P,\tht}$ & Isometry and center in the $\tht$ component & \eqref{e:isometry}, \eqref{e:centers}\\
$\kap,\ \ga,\ j_0,\ J,\ \tau$ & Parameters in the passage between cubes & \eqref{e:parameters}\\
$X,\ H_j,\ T$ & Initial side, successive sides and top scale & \eqref{e:group}, \eqref{e:ladder}\\
$(\om_j,s_j)$ & Direction and signed distance of a tangent line & \eqref{e:site}\\
$\mathfrak A_{p,L}(g)$ & $L_p$ norm of square averages at side $L$ & Section~\ref{s:general}\\
\end{tabular*}
\endgroup

\section{Preliminaries on the wave equation}\label{s:wave}

\subsection{Estimates for the cone}
We state the two external results used in the proof, in the
normalizations needed here. The first gives both local smoothing
and a square function inequality. The second is an $L_6$
decoupling inequality.
All frequency intervals in this subsection are fixed compact
subintervals of $(0,\infty)$. We allow constants to depend on these
intervals. For $R\ge2$ we have
\Be\label{e:ls}
 \|e(t|D|)P_\chi f\|_{L_4(\R^2\times[-R,R])}
          \lc_{\eps,\chi} R^{1/4+\eps}\|f\|_4,\qquad \eps>0 .
\Ee
In fact the local smoothing theorem of Guth, Wang and Zhang
\cite[Theorem 1.2]{GWZ} on $[1,2]$ has Sobolev exponent $\eps$
at $4$. Apply it to $(P_\chi f)(R\,\cdot)$ and its half-wave.
The data have frequencies comparable to $R$, so the two Sobolev
norms of orders $\eps$ and $\eps-1$ for the initial value and
its time derivative are bounded by
$C_\eps R^{\eps-2/4}\|f\|_4$. This follows by rescaling the
smooth multipliers to a fixed annulus. Changing the three
space-time variables back costs $R^{3/4}$. Sum over dyadic
intervals and use time reversal for negative times. On $[-1,1]$
four integrations by parts in the compact annular frequency
region give uniformly integrable kernels.

Let $0<h\le1$ and let $f_\tht$ have Fourier support in
\Be\label{e:sector}
 \{(\xi,\rho):c\le\rho\le C,\quad
       |\xi/|\xi|-\tht|\le C h,\quad
       \big||\xi|-\rho\big|\le C h^2\},
\Ee
where the directions are separated by at least $c h$.
We use the following two inequalities on $\R^3$,
\begin{align}
 \left\|\sum_\tht f_\tht\right\|_4
    &\lc_\eps h^{-\eps}
       \left\|\left(\sum_\tht |f_\tht|^2\right)^{1/2}\right\|_4 ,
                \label{e:rs}\\
 \left\|\sum_\tht f_\tht\right\|_6
    &\lc_\eps h^{-\eps}
        \left(\sum_\tht\|f_\tht\|_6^2\right)^{1/2}.
                \label{e:bd}
\end{align}
These are the square function theorem of Guth, Wang and Zhang
\cite[Theorem 1.1]{GWZ} and the cone decoupling theorem of
Bourgain and Demeter \cite[Theorem 1.2]{BD}, respectively.
In \eqref{e:bd} the exponent is $2n/(n-2)=6$ for $n=3$.
The square function estimate holds for arbitrary functions with
the stated supports, as noted in \href{https://arxiv.org/pdf/1909.10693}{footnote 1}
of the preprint of \cite{GWZ}. To obtain these normalizations,
first localize $\rho$ by a fixed finite smooth partition and dilate. On the right of \eqref{e:rs} a common smooth
localization is bounded by the $L_1$ norm of its convolution
kernel, by Minkowski's inequality. One can enlarge the thickness
to $(C_1h)^2$ and use sectors of angular width comparable to $C_1h$.
Choose $C_1$ large. Two translated angular partitions suffice to
place each original arc inside one of the new arcs. Within each
partition divide the indices into a bounded number of classes so
that no two indices in a class use the same new arc. This also
gives \eqref{e:bd} from the formulation with disjoint sectors.
For $h$ bounded below the triangle inequality suffices. Reflection
allows the other sheet of the cone. When we have both sheets away
from the origin we split them by fixed smooth multipliers after
dilation.

\subsection{An elementary stationary phase formula}
We give the details needed for the changes between polar and
Cartesian coordinates. For a smooth $b$ on $S^1$, write
$\|b\|_{C^j}=\max_{l\le j}\|\partial_\om^l b\|_\infty$, where
$\partial_\om$ is differentiation with respect to angle.
For $s\ge1$, $\rho$ in a fixed positive compact interval and
$\nu\in S^1$, we have
\Be\label{e:stationary}
 \begin{split}
 &\int_{S^1}e(s\rho\inn{\nu}{\om})b(\om)\dd\om\\
 &\quad=(s\rho)^{-1/2}\sum_{\pm}e(\pm s\rho)
       \big\{c_\pm b(\pm\nu)+E_\pm(s,\rho,\nu)\big\},\\
 &|\partial_\rho^j E_\pm(s,\rho,\nu)|
          \le C_j s^{-1}\|b\|_{C^{2j+6}},
       \qquad c_\pm=e(\mp1/8).
 \end{split}
\Ee
To verify this, use smooth cutoffs about $\nu$ and $-\nu$. At the
first point set $u=2\sin(\alpha/2)$, with $\alpha$ the angle from
$\nu$. Then $\cos\alpha=1-u^2/2$. If $v$ denotes the amplitude
including the Jacobian and cutoff, the remaining integral is
\[
 \int e(-s\rho u^2/2)v(u)\dd u
  =\frac{e(-1/8)}{\sqrt{s\rho}}
       \int e(\zeta^2/(2s\rho))\wh v(\zeta)\dd\zeta .
\]
Indeed insert $\exp(-\pi\epsilon u^2)$ and apply Fourier
inversion to $v$. The inner integral is
$(\epsilon+i s\rho)^{-1/2}\exp(-\pi\zeta^2/(\epsilon+i s\rho))$,
using the square root with positive real part. One can pass to
the limit by dominated convergence against $|\wh v|$. Replacing the last exponential by one gives $v(0)=b(\nu)$.
The difference and its first $j$ derivatives in $\rho$ are bounded
by $C_j s^{-1}(1+|\zeta|)^{2j+2}$. Fourier inversion and integration
by parts give the stated error. At the other point the signs
are reversed. On the complement the angular derivative of the
phase has size comparable to $s$. After removing $e(s\rho)$
and differentiating $j$ times, $j+3$ integrations by parts
suffice there. This proves \eqref{e:stationary}.

For later use let $\phi=\check\chi$ on the real line, extending
$\chi$ by zero. To avoid confusion with a two-dimensional inverse
transform, we always write $\phi$ for this one-dimensional function.
If $b_P$ is a smooth angular function, let $F_P[b_P]$ stand for
\eqref{e:atom} with the additional factor $b_P(\om)$. For $b_P=1$
we have
\Be\label{e:tail}
 |F_P(x)|\lc_N(1+\big||x-y|-r\big|)^{-N},\qquad
 \|F_P\|_1\lc r .
\Ee
Indeed, for $|x-y|\asymp r$ use \eqref{e:stationary} followed by
integration by parts in $\rho$. When $|x-y|$ is outside $[r/2,2r]$,
the gradient of $(x-y)\cdot\xi-r|\xi|$ has length at least
$c(r+|x-y|)$. Dividing the phase by $r+|x-y|$ gives bounded
derivatives on the annulus. Repeated integration by parts in $\xi$
then gives the bound, absorbing the prefactor $\sqrt r$ by one
extra integration. Bounded $r$ and $|x-y|$ cause no difficulty.
Polar integration gives the second assertion.

We need a version of this argument in which the origin of polar
coordinates is the same for many circles. Suppose $L\le r<2L$,
$|y-y_0|\le Z$, $1\le Z\le L/10$ and
$\|\partial_\om^j b_P\|_\infty\le C_j D^j$, $D\ge1$. For
$L/2\le s\le4L$ one has
\Be\label{e:comparison}
 \begin{split}
 F_P[b_P](y_0+s\nu)
   &=c_+\sqrt{r/s}\, b_P(\nu)
                  \phi(s+y_0\cdot\nu-\pi_\nu P)+E_P(s,\nu),\\
 |E_P(s,\nu)|
   &\lc L^{-1}(D+Z)^{20}(1+|s-r|)^{-4}.
 \end{split}
\Ee
Outside this range the left side is bounded by
$C(D+Z)^{20}(1+L+s)^{-6}$. To see the first assertion, apply
\eqref{e:stationary} with the amplitude
$b_P(\om)e(-\rho(y-y_0)\cdot\om)$ in the polar inverse transform.
There is a factor $\sqrt{r\rho}$ before angular integration. The
positive term gives the formula displayed above. The negative term
has radial argument $-s-r-(y-y_0)\cdot\nu$ and is rapidly decreasing
in $L$. Up to four $\rho$ derivatives of the two errors cost at
most $C(D+Z)^{20}/L$, by the product rule in \eqref{e:stationary}.
Integrating in $\rho$ gives the indicated decay. Outside the stated
range use the gradient argument for \eqref{e:tail}, now with
$|x-y|\le s+Z$ or $|x-y|\ge s-Z$.

\subsection{One interval of radii}
In the rest of the paper $\pc=4/3$. For a finite $1$-separated set
with $L\le r<2L$, $L\ge1$, we claim
\Be\label{e:short}
 \left\|\sum_P a_P F_P\right\|_{\pc}
       \lc_\eps L^{1/\pc+\eps}
                    \left(\sum_P|a_P|^{\pc}\right)^{1/\pc}.
\Ee
In the dual inequality divide the sample at $P$ by $\sqrt r$.
It is the value at $(y,r)$ of
$u(y,t)=e(t|D|)P_{\chi_1}g(y)$, where
$\chi_1(\rho)=\rho^{-1/2}\overline{\chi(\rho)}$. Since $u$ has
space-time Fourier support in a fixed ball, it is reproduced by a
Schwartz kernel. H\"older's inequality therefore gives
\[
 |u(P)|^4\lc_N\int_{\R^3}|u(W)|^4(1+|P-W|)^{-N}\dd W .
\]
For $W=(z,t)$ the sum of the weights over $P$ is at most
$C(1+\dist(t,[L,2L]))^{-8}$ if $N\ge14$, by packing.
Apply \eqref{e:ls} for $|t|\le4L$ and on the successive doubled
intervals. We get
$\sum_P |u(P)|^4\lc_\eps L^{1+4\eps}\|g\|_4^4$.
Multiplication by $\sqrt r$ in the dual sum proves \eqref{e:short}.

\section{A distribution estimate and its application}\label{s:distribution}

We first reduce \eqref{e:discrete} to an estimate for coefficients
bounded by one. All sums of parameters in the proof are finite.
Letters $L$ denoting radius scales range over powers of two with
$L\ge1$.

\begin{proposition}\label{p:distribution}
Let $U\ge2$ be dyadic. Suppose that $S_L$ consists of
parameters with $L\le r<2L$, that $\bigcup_L S_L$ is $1$-separated,
and that
\Be\label{e:density}
 \#(S_L\cap B)\le U h
 \quad\text{for every ball $B$ of radius $1\le h\le L$ in $\R^3$}.
\Ee
Put $G=\sum_L\sum_{P\in S_L} a_P F_P$, where $|a_P|\le1$,
and $M=\sum_L L\#S_L$. If $\lam\ge U^{3/4}$ and
$V$ is the least power of two at least $\max(U,\lam)$, then
for every $\del>0$,
\Be\label{e:distribution}
 |\{x:|G(x)|>\lam\}|\lc_\del V^\del M\lam^{-4/3}.
\Ee
\end{proposition}

We shall prove this proposition in Section~\ref{s:combine}.
Allowing $V$ to increase with $\lam$ is useful. In particular
we will have no need for a preliminary $L_2$ bound for $G$.

\begin{proof}[Proof of \eqref{e:discrete} assuming Proposition~\ref{p:distribution}]
Discard zero coefficients. Fix $j\in\Z$ and let $E_{j,L}$ be
the set with $2^j\le|c_P|<2^{j+1}$ and $L\le r<2L$. For
$P\in E_{j,L}$ put
\[
 d(P)=\sup_{\substack{P\in B\\1\le \operatorname{rad}(B)\le L}}
          \frac{\#(E_{j,L}\cap B)}{\operatorname{rad}(B)} .
\]
This is at least one. Assign $P$ to $S_{j,U,L}$ if
$U/2\le d(P)<U$, for $U=2,4,\ldots$. For fixed $j,U$ these
sets satisfy \eqref{e:density} by considering any one of their
points in the ball. Write
\[
 M_j=\sum_L L\#E_{j,L},\qquad
 G_{j,U}=\sum_L\sum_{P\in S_{j,U,L}}2^{-j-1}c_P F_P .
\]

We need a support estimate for small values of $G_{j,U}$.
Choose for each of the parameters at scale $L$ a ball containing
it and containing at least $Uh/4$ points of $E_{j,L}$, where
$h$ is its radius. Keep disjoint balls in decreasing order of
radius, omitting any ball meeting one already kept. The triples
of the kept balls cover all the selected parameters. The sum of
the radii is at most $4\#E_{j,L}/U$. For a kept ball of radius
$h$, all the circles associated with its triple lie within
distance $C h$ of any one of these circles. Their neighborhoods
of width $W\ge1$ have union of area at most
\[
 C\{L(h+W)+(h+W)^2\}\lc LhW^2 ,
\]
since $1\le h\le L$. With $W=U^{\del/2}$, summation gives a
set of area at most $C U^{-1+\del}M_j$. By \eqref{e:tail} the
$L_1$ norm of $G_{j,U}$ off this set is at most
$C_\del U^{-2}M_j$. Indeed, polar integration of
\eqref{e:tail} with exponent $N+3$ gives
\[
 \int_{\{||x-y|-r|>W\}}|F_P(x)|\dd x\lc_N r W^{-N}.
\]

Put $\lam_n=2^n U^{3/4}$, $n\in\Z$. The support estimate and
Proposition~\ref{p:distribution}, respectively, give
\Be\label{e:layers}
 |\{|G_{j,U}|>\lam_n\}|\lc_\del U^{-1+\del}M_j\, b_n,\qquad
 b_n=\begin{cases}
  2^{-n},& n<0,\\
  2^{-n(4/3-\del)},&n\ge0 .
 \end{cases}
\Ee
Indeed, in the second case $V\le 2^{n+1}U$.
Let $G_{j,U,n}$ be $G_{j,U}$ restricted to
$\lam_n<|G_{j,U}|\le2\lam_n$. At a given point, for fixed $n,U$,
the sum of $2^j$ over the nonzero terms is at most twice its
largest term. Consequently,
\[
 \left\|\sum_j2^{j+1}G_{j,U,n}\right\|_p^p
 \lc_\del \lam_n^p U^{-1+\del}b_n\sum_j2^{jp} M_j .
\]
Choose $0<\del<\min(4/3-p,1-3p/4)$. The series
$\sum_n2^n b_n^{1/p}$ and
$\sum_U U^{3/4-(1-\del)/p}$ both converge, using $p>1$ for
the negative $n$. The triangle inequality in $n,U$ proves
\eqref{e:discrete}, since
$\sum_j2^{jp}M_j\le\sum_P r|c_P|^p$.
\end{proof}

Here is the form of the decomposition that we shall use to prove
Proposition~\ref{p:distribution}. Put $E=\lam^{2/3}$. For radii
larger than a fixed power of $V$ we seek a splitting
$G_{\rm large}=G_1+G_2$ with
\Be\label{e:splitgoal}
 \|G_1\|_1\lc_\del V^\del E^{-1/2}M,\qquad
 \|G_2\|_2^2\lc_\del V^\del E M .
\Ee
The two bounds give the same power of $\lam$ in Chebyshev's
inequality. We describe the two steps separately.
Proposition~\ref{p:iterate} will give the $L_1$ bound summed over
parameter cubes, together with bounds for the sum of local
squared $L_2$ norms. The $L_1$ estimates can be added directly.
Proposition~\ref{p:glue} will be used for the $L_2$ estimates.
It permits a further change, small in $L_1$, after which the
global squared norm is bounded by the sum of the local ones and
an error of order $M$.

\section{A local estimate with angular cutoffs}\label{s:flat}

For $P=(y,r)$ in this section and the next, $r$ may be any real
number. For a Schwartz function $\phi$ on $\R$ whose Fourier
transform is compactly supported away from zero, put
\[
 \HH_Q(\phi,b)(\om,t)
    =\sum_{P\in\Pp\cap Q}a_P b(P,\om)\phi(t-\pi_\om P).
\]
The norms are taken with respect to $d\om\,dt$. We first establish
the estimate without the factor $b$.

\begin{lemma}\label{l:flat}
For every $1$-separated set in a cube $Q$ of side $Z\ge2$,
\Be\label{e:flat}
 \|\HH_Q(\phi,1)\|_{\pc}
     \lc_{\eps,\phi} Z^\eps
              \left(\sum_{P\in Q}|a_P|^{\pc}\right)^{1/\pc}.
\Ee
The constant is uniform for a bounded family of Schwartz functions
with Fourier supports in a common compact subset of
$\R\setminus\{0\}$.
\end{lemma}

\begin{proof}
By splitting and conjugating we may take $\wh\phi=\chi$ supported in
$(0,\infty)$. Translation of the parameter set by $P_0$ translates
$t$ by $\pi_\om P_0$, which preserves the norm. Take
$L=(100 Z)^{40}$ and translate the cube so that $|y|\le Z$,
$L\le r\le L+Z$. Apply \eqref{e:comparison} with $y_0=0$ to
\[
 S=\sum_P a_P\sqrt{L/r}\, F_P .
\]
On $L/2\le s\le4L$ the main term of $S(s\om)$ is
$c_+\sqrt{L/s}\,\HH_Q(\phi,1)(\om,s)$. In $d\om\,ds$ the
$L_{\pc}$ norm of the error is at most
$C L^{-1}Z^{20}\sum_P|a_P|$. Outside this interval the norm of
$\HH_Q(\phi,1)$ is at most $C_N L^{-N}\sum_P|a_P|$, since
$|\pi_\om P-L|\le2Z$. By packing,
$\sum|a_P|\lc Z^{3/4}(\sum|a_P|^{\pc})^{1/\pc}$.
For the main estimate use
$L^{-1/\pc}\|S\|_{\pc}$ and \eqref{e:short} with loss exponent
$\eps/40$. These bounds prove the lemma. All the estimates used
only finitely many Schwartz seminorms on the prescribed band.
\end{proof}

For $D\ge10$ let $\Theta_D$ be a maximal $D^{-1}$-separated
subset of $S^1$. Use a smooth nonnegative partition of unity
$\lam_{D,\tht}$ on $|\om-\tht|\le2/D$ with derivatives of order
$j$ bounded by $C_j D^j$. Normalize the sum of translates of a
fixed bump to obtain such a partition. Define
\Be\label{e:linear}
 \LL_{D,\tht}P=\left(\pi_\tht P,\
             \frac{y\cdot\tht^\perp}{D},\
             \frac{y\cdot\tht}{D^2}\right).
\Ee
For $|v|\le3$ set
$\om_\tht(v)=\tht\sqrt{1-v^2/D^2}+\tht^\perp v/D$.
If $\LL_{D,\tht}P=(b,z,a)$, we have the identity
\Be\label{e:quadratic}
 \pi_{\om_\tht(v)}P=b+vz-a\kappa_D(v),\qquad
 \kappa_D(v)=\frac{v^2}{1+\sqrt{1-v^2/D^2}} .
\Ee
In particular, the derivatives of $\kappa_D$ of any fixed order
are uniformly bounded on this interval.

\begin{lemma}\label{l:masked}
Fix a positive integer $k$ and a band $c\le|\rho|\le C$.
Let $10\le D_1\le\cdots\le D_k$. Suppose
\Be\label{e:cutoff}
 m_i(P,\om)=\sum_{\tht\in\Theta_{D_i}}\lam_{D_i,\tht}(\om)
          b_{i,\tht}(\LL_{D_i,\tht}P),
       \qquad b_j(P,\om)=\prod_{i=1}^j m_i(P,\om),
\Ee
where $b_{i,\tht}$ are Schwartz functions of modulus at most one
and $\supp\wh b_{i,\tht}\subset B(0,c_0)$ in $\R^3$.
Constants of modulus at most one are also allowed. If $c_0$ is
sufficiently small in terms of the band and $k$, then
\eqref{e:flat} holds with $1$ replaced by $b_j$, for
$1\le j\le k$, $Z\ge D_j^2$ and $\wh\phi$ supported in the given
band. The constant is independent of the functions $b_{i,\tht}$.
\end{lemma}

\begin{proof}
Write
\[
 \EE g(P)=\int_{S^1}(\phi^* *_t g)(\om,\pi_\om P)\dd\om,
 \qquad \phi^*(t)=\overline{\phi(-t)} .
\]
By the dual of \eqref{e:flat}, applied to the intersection of
$Q$ with each translate of $\Z^3$ and integrated over translations
in $[0,1)^3$, we have
$\|\EE g\|_{L_4(Q)}\lc_\eps Z^\eps\|g\|_4$.
Let $w_Z(P)=w((P-P_Q)/Z)$, where $P_Q$ is the center and $w$
is a Schwartz function with Fourier support in $B(0,c_0)$ and
$|w|\ge1$ on $[-1,1]^3$. A suitable dilation and multiplication
by a constant give this choice. Applying the cube estimate on
successive doubles of $Q$ gives
\Be\label{e:weighted}
 \|w_Z\EE g\|_4\lc_\eps Z^\eps\|g\|_4.
\Ee

The dual expression for the desired estimate is
\[
 V(P)=\int_{S^1}\overline{b_j(P,\om)}
             (\phi^* *_t g)(\om,\pi_\om P)\dd\om .
\]
We may assume that $g$ is smooth with rapid decay and that the
band is positive. Expand $w_ZV$ as a sum over
$(\tht_1,\ldots,\tht_j)$. Before the multiplication by $w_Z$ and
the $b_{l,\tht_l}$ factors, each term has frequencies
$(\rho\om,\rho)$ where $\om$ belongs to all $j$ arcs. At step $i$
only the factors with $l\ge i$ will still be present. Their shifts
of frequency, including possible changes of sign from conjugation,
are of the form
\[
 (s_l\tht_l+v_l\tht_l^\perp/D_l+a_l\tht_l/D_l^2,\ s_l),
 \qquad |s_l|,|v_l|,|a_l|\le c_0.
\]
Since $|\tht_i-\tht_l|\le4/D_i$, the total transverse component
relative to $\tht_i$ is $O_k(D_i^{-1})$. The difference of the
longitudinal component from the time frequency is $O_k(D_i^{-2})$.
For the latter use
$1-\tht_i\cdot\tht_l=|\tht_i-\tht_l|^2/2$ and
$|\tht_i\cdot\tht_l^\perp|\le4/D_i$. The shift from $w_Z$ is
$O(c_0/Z)$, and the time frequency stays in $[c/2,2C]$. The
resulting sector is therefore of the form \eqref{e:sector} with
$h=1/D_i$, including the sum over the finer directions.

Apply \eqref{e:rs} in $\tht_1$ and use $|b_{1,\tht_1}|\le1$
inside the square function. Next use \eqref{e:rs} in $\tht_2$
with $\tht_1$ as a vector index, then remove $b_{2,\tht_2}$.
Continuing in this order, and putting
$\lam_{\boldsymbol\tht}=\prod_i\lam_{D_i,\tht_i}$, we obtain
\[
 \|w_Z V\|_4
 \lc_{\epsilon,k} Z^{j\epsilon}
 \left\|\left(\sum_{\boldsymbol\tht}
   |w_Z\EE(\lam_{\boldsymbol\tht}g)|^2\right)^{1/2}\right\|_4
 \lc_{\epsilon,k} Z^{(j+1)\epsilon}\|g\|_4 .
\]
The last step uses \eqref{e:weighted} and
$\sum|\lam_{\boldsymbol\tht}|^2\le1$. For both vector estimates
one multiplies the vector coordinates by independent random signs
and sums before applying the scalar inequality. Indeed, for vectors
$u_i$ in a Hilbert space,
\[
 \left(\sum_i\|u_i\|^2\right)^2\le
 {\mathbb E}\left\|\sum_i\epsilon_i u_i\right\|^4
 \le3\left(\sum_i\|u_i\|^2\right)^2
\]
by Jensen's inequality and expansion. On the square function side
the Hilbert space consists of the current angular coordinates.

Finally $w_ZV$ has Fourier support in a fixed ball. The reproducing
kernel argument used for \eqref{e:short}, with bounded sum of the
weights for a $1$-separated set, gives
$\sum_{P\in\Pp\cap Q}|V(P)|^4\lc\|w_ZV\|_4^4$. Take
$\epsilon=\eps/(k+1)$ and use duality. The negative band is
handled by conjugation.
\end{proof}

\section{Iteration of the local estimate}\label{s:iterate}

Fix a profile $\phi$ as in Lemma~\ref{l:flat}. We use the same
translate of the dyadic grid at all scales. If $\ell(Q)=Z$ occurs
under a summation sign we sum over this grid in $\R^3$.

\begin{proposition}\label{p:iterate}
Let $V\ge2$ be dyadic, $1\le E\le V$ and $k\ge1$. Fix an
integer $B\ge10$ and set
\Be\label{e:scales}
 Z_0=1,\qquad D_i=(VZ_{i-1})^B,\quad X_i=D_i^2,\quad
 Z_i=V^2D_i^2,\qquad 1\le i\le k .
\Ee
Put
\Be\label{e:recursion}
 m_0^*=1,\qquad m_i^*=\big((m_{i-1}^*)^2/E\big)^{1/4}
                = E^{-(1-2^{-i})/2}.
\Ee
Let $\Pp$ be a finite $1$-separated set with $N$ elements,
$|a_P|\le1$ and $b_0=1$. For every $0<\eps<1$ one can choose
the factors in \eqref{e:cutoff} with $0\le b_{i,\tht}\le1$ so that
\begin{align}
 \sum_{\ell(Q)=Z_k}\|\HH_Q(\phi,b_k)\|_1
       &\lc_\eps V^\eps m_k^* N, \label{e:retain}\\
 \sum_{\ell(Q)=X_i}\|\HH_Q(\phi,b_{i-1}-b_i)\|_2^2
       &\lc_\eps V^\eps E N,\qquad 1\le i\le k .\label{e:remove}
\end{align}
Constants may depend on $k,B,\phi$. For every $l\ge0$,
$|\partial_\om^l b_i(P,\om)|\le C_{l,k} D_i^l$.
\end{proposition}

\begin{proof}
Take $\phi_k=\phi$ and choose $\phi_{k-1},\ldots,\phi_0$
with smooth Fourier transforms in a common compact band away from
zero so that $\wh\phi_{i-1}=1$ on the $2c_0$ neighborhood of
$\supp\wh\phi_i\cup\supp\wh\phi$. This is possible by nesting
slightly larger intervals and taking $c_0$ small enough for
Lemma~\ref{l:masked}. Write $\epsilon=\eps/4$. By that lemma
the $\pc$-th powers on the cubes of side $Z_i$ have sum at most
$C V^\epsilon N$ for the profile $\phi_i$ and the first $i$
factors. Here we choose the exponent in the lemma after fixing
$B,k$, since each $Z_i$ is a fixed power of $V$.

We prove by induction that
\Be\label{e:induct}
 \sum_{\ell(C)=Z_{i-1}}\|\HH_C(\phi_{i-1},b_{i-1})\|_1
       \lc V^\epsilon m_{i-1}^* N.
\Ee
For $i=1$ use the triangle inequality. For one step put
\[
 Z=Z_{i-1},\quad D=D_i,\quad X=D^2,\quad
 m=m_{i-1}^*,\quad A=E/m,\quad W=100 V^\epsilon .
\]
In particular $Z/D\le V^{-1}\le m$. We shall test the mass of
cubes of the single side $W$ in the coordinates \eqref{e:linear}.
The choice $A=E/m$ balances the two estimates. If the incoming
mass is at most $mN$, the part of density at most $A$ costs
about $AmN=EN$ in squared norm. The other part is concentrated
on a set of measure at most $mN/A$. Applying the $L_{4/3}$
estimate on this set gives the power $(m/A)^{1/4}$ in
\eqref{e:recursion}. We give the details, including the small
losses, below.

\medskip
\noindent{\it A measure for each direction.}
Choose $P_C\in\Pp\cap C$ for each nonempty cube of side $Z$.
Fix $\tht\in\Theta_D$ and abbreviate $\LL=\LL_{D,\tht}$ and
$\om=\om_\tht(v)$. Define
\[
 w_P(v)=\pi_\om(P-P_C),\qquad
 h_C(v,x)=\sum_{P\in C}a_P b_{i-1}(P,\om)\phi_{i-1}(x-w_P(v)).
\]
Let $\mathbf e=(0,0,1)$ and put $P_{C,n}=P_C+n\mathbf e$
for $n\in\Z$. Place the following mass at $\LL P_{C,n}$,
adding the masses at coincident points,
\Be\label{e:mass}
 \begin{split}
 \alpha_{C,n,\tht}={}&\int_{-3}^3\int_\R
       (1+|x-n|)^{-12}|h_C(v,x)|\dd x\dd v\\
 &+\frac ZD\sum_{P\in C}
       (1+|n-\pi_\tht(P-P_C)|)^{-12}.
 \end{split}
\Ee
Call the resulting measure $\mu_\tht$. Since
$d\om\asymp D^{-1}dv$ in this chart and the enlarged arcs have
bounded overlap, summing in $n$ and using \eqref{e:induct} yields
\Be\label{e:totalmass}
 D^{-1}\sum_\tht\|\mu_\tht\|\lc V^\epsilon m N .
\Ee
The second line of \eqref{e:mass} contributes at most $C(Z/D)N$.

We record also, for $|v|\le5/2$, $|x-n|\le2$ and any fixed $l,j$,
\Be\label{e:localmass}
 |\partial_v^l\partial_x^j h_C(v,x)|\lc_{l,j}\alpha_{C,n,\tht}.
\Ee
Indeed $w_P(v)-w_P(0)$ with all its derivatives on $[-3,3]$ is
$O_l(Z/D)$. Positive order $v$ derivatives of $b_{i-1}$ are
$O_l(Z/D)$ as well, since the earlier angular scales are at most
$Z$. This proves the assertion for $l\ge1$ using the second line of
\eqref{e:mass}. For $l=0$ reproduce $h_C$ in $x$ by a Schwartz
function whose transform equals one on $\supp\wh\phi_{i-1}$.
Differentiating this convolution and averaging in $v$ bounds the
average by the first line. The difference from the average is
bounded by the estimate for one $v$ derivative.

\medskip
\noindent{\it The new factor and the $L_1$ estimate.}
Tile the range of $\LL$ by cubes of side $W$. Call such a cube
$B'$ heavy if $\mu_\tht(B')> AW$. There are only finitely many
heavy cubes, with
\[
 W\#\{B'\text{ heavy}\}\le A^{-1}\|\mu_\tht\|.
\]
Let $\beta$ be a nonnegative Schwartz function of integral one
with Fourier support in $B(0,c_0)$. One can take the normalized
square of the modulus of the inverse transform of a bump in
$B(0,c_0/2)$. Set
\[
 b_{i,\tht}=\beta*\ind_{\bigcup_{B'\ {\rm heavy}}5B'}
\]
and use \eqref{e:cutoff}. The functions take values in $[0,1]$.
The angular derivative estimates in the proposition now follow
by the product rule. In the $4$-neighborhood of a heavy cube,
$1-b_{i,\tht}$ and its derivatives of any fixed order are bounded
by $C_M V^{-M}$ for every $M$. Outside the union of $7B'$ the
same is true of $b_{i,\tht}$. These bounds follow by integrating
tails of $\beta$ and its derivatives at distance at least $W/2$.
They are independent of the number of heavy cubes.

For each $Q$ of side $Z_i$, form a set $\mathcal U_Q$ as follows.
If $Q$ meets $\LL^{-1}(7B')$, include the strip
\[
 |\om-\tht|\le2/D,\qquad
 |t-\pi_\om P_{B'}|\le C W ,
\]
where $P_{B'}$ is the inverse image of the center of $B'$.
Take the union over all heavy cubes and directions. By
\eqref{e:quadratic}, $|\pi_\om(P-P_{B'})|\le C W/2$ on that arc
when $\LL P\in7B'$, for a sufficiently large $C$.
Also $\|\LL^{-1}\|\lc D^2$, so each inverse image meets a bounded
number of cubes of side $Z_i=V^2D^2$. We obtain
\Be\label{e:strip}
 \sum_Q|\mathcal U_Q|
 \lc (DA)^{-1}\sum_\tht\|\mu_\tht\|
 \lc V^\epsilon (m/A)N .
\Ee
Off these sets the sum of the $L_1$ norms of
$\HH_Q(\phi_i,b_i)$ is at most $C_M V^{-M}N$. For each term of
the angular partition use the smallness of $b_{i,\tht}$ or integrate
the tail of $\phi_i$ for $|t-\pi_\om P|\ge CW/2$. On the sets use
H\"older's inequality, also in the cube index, and
Lemma~\ref{l:masked}. The result is at most
\[
 C\big(V^\epsilon(m/A)N\big)^{1/4}
       \big(V^\epsilon N\big)^{3/4}
       = C V^\epsilon m_i^* N .
\]
This proves the induction and \eqref{e:retain}.

\medskip
\noindent{\it The $L_2$ estimate.}
Fix a cube $Q$ of side $X$ and a direction $\tht$. Since the grids
are nested, $Q$ is partitioned into cubes $C$ of side $Z$.
Write $b=1-b_{i,\tht}$, $e_1=\LL\mathbf e=(1,0,0)$ and set
\[
 \Delta_P(v)=\LL(P-P_C)-w_P(v)e_1 .
\]
The function $\Delta_P$ and all its fixed-order derivatives are
$O(Z/D)$ on $|v|\le3$. We claim that, in the variable
$x=t-\pi_\om P_C$, the sum on $C$ for this direction, without
the angular partition factor, is exactly $\phi*_x H_C(v,x)$,
where
\Be\label{e:exact}
 H_C(v,x)=\sum_{P\in C}a_P b_{i-1}(P,\om)
   b(\LL P_C+xe_1+\Delta_P(v))\phi_{i-1}(x-w_P(v)).
\Ee
In fact for fixed $P,v$ the factor containing $b$ has Fourier
support in $[-c_0,c_0]$ as a function of $x$. At $x=w_P(v)$
it has value $b(\LL P)$. Start with the point mass at $w_P(v)$
in place of $\phi_{i-1}(x-w_P(v))$. The difference of the two
transforms vanishes on the $2c_0$ neighborhood of
$\supp\wh\phi$. Multiplication by the factor containing $b$
moves frequencies by at most $c_0$, so the final convolution by
$\phi$ kills this difference. This proves the identity, also for
the constant part of $b$.

To estimate \eqref{e:exact}, subtract
$b(\LL P_C+xe_1)h_C(v,x)$. The difference of the two $b$ factors,
with any fixed number of $v,x$ derivatives, is $O(Z/D)$ by the
mean value theorem and the uniform derivative bounds for $b$.
Thus \eqref{e:localmass} holds for $H_C$ as well. The term with
$h_C$ is the reason for using the absolute value of the sum in
the first line of \eqref{e:mass}.

Insert a smooth partition $\sum_{n\in\Z}\zeta(x-n)=1$,
$\supp\zeta\subset[-2,2]$, in \eqref{e:exact} before convolution.
If $\LL P_{C,n}$ lies in a heavy cube, the factor containing $b$
on this support is $O_M(V^{-M})$, since
$|(x-n)e_1+\Delta_P(v)|\le4$. For each $P$ the sum of all these
pieces is bounded in $L_2(dv\,dx)$ on $|v|\le5/2$ by
$C_M V^{-M}$, using bounded overlap and then convolution by
$\phi$. After the angular partition and the change of variables,
the sum of the squared errors over $Q$ is at most
\[
 C_M V^{-2M}\sum_Q(\#(\Pp\cap Q))^2\lc_M V^{-2M}X^3 N .
\]
Here $D^{-1}$ from each chart cancels the number $O(D)$ of
charts, and the charts have bounded overlap. We may take $M$
large, since $X$ is a fixed power of $V$.

For every remaining index $I=(C,n)$ put $P_I=P_{C,n}$ and
$\alpha_I=\alpha_{C,n,\tht}$. Including the angular cutoff, its
contribution in the original variable is
\[
 u_I(v,t-\pi_{\om_\tht(v)}P_I).
\]
The function $u_I$ is supported in $|v|\le 5/2$, is band-limited
in its second variable to $\supp\wh\phi$, and satisfies
\[
 |\partial_v^l\partial_t^j u_I(v,t)|
       \lc_{l,j,M}\alpha_I(1+|t|)^{-M}.
\]
These properties follow by translating $x$ by $n$, restricting
to $|x-n|\le2$ and convolving with $\phi$.

Take two such indices in $Q$ and write
$(b',z',a')=\LL(P_I-P_{I'})$. Their scalar product in the chart
is bounded by
\Be\label{e:rapid}
 C D^{-1}\alpha_I\alpha_{I'}
             (1+|\LL(P_I-P_{I'})|)^{-6}.
\Ee
Indeed, by Plancherel in $t$ the phase, up to sign, is
$\rho(b'+vz'-a'\kappa_D(v))$. The smooth density in $v$, after
removing $D^{-1}$, has bounded derivatives. The essential point is
\[
 |a'|=\frac{|(y_C-y_{C'})\cdot\tht|}{D^2}
          \le \sqrt{2}\,X/D^2=\sqrt{2},
\]
irrespective of $n,n'$. If $|b'|+|z'|$ is large and
$|z'|\ge (|b'|+|z'|)/10$, integrate six times in $v$. The phase
derivative has size comparable to $|b'|+|z'|$ since $|\rho|$
is bounded below. Otherwise the derivative in $\rho$ has this
size and one integrates in $\rho$. Bounded differences are
handled directly. The bounds for the differentiated Fourier
amplitudes follow from the preceding estimates on $u_I$.

Each cube of side $W$ contributes at most $AW$ in remaining
mass. For every $x\in\R^3$ the cubes in the grid satisfy
\[
 \sum_{B'}(1+\dist(x,B'))^{-6}\lc1
\]
uniformly for $W\ge1$. Indeed, the $l$-th layer of
cubes has $O((1+l)^2)$ members at distance at least
$(l-1)W$ for $l\ge2$. Thus the sum in $I'$ of the weight in
\eqref{e:rapid} times $\alpha_{I'}$ is at most $C A W$.
All sums converge absolutely by \eqref{e:totalmass}.
Sum first over $I$, then over $Q,\tht$, using bounded overlap in
$\om$. By \eqref{e:totalmass} the result is at most
$C A W V^\epsilon m N\lc V^{2\epsilon} E N$.
Together with the error bound this proves \eqref{e:remove}.
\end{proof}

\section{Projections onto planes}\label{s:planes}

We now prove the geometric estimates used to combine the cubes
in \eqref{e:remove}. The projection in this section takes values
in a plane. It will be useful to distinguish it from the scalar
projection $\pi_\tht$. Put
\[
 \ga_\tht=2^{-1/2}(-\tht,1),\quad
 u_\tht=(\tht^\perp,0),\quad n_\tht=2^{-1/2}(\tht,1),\qquad
 \Pi_\tht x=x-(x\cdot\ga_\tht)\ga_\tht .
\]
The first three vectors form an orthonormal frame. Fix a Schwartz
function $\Psi$ on $\R^3$ such that $\wh\Psi$ is one on the unit
ball and zero off the ball of radius two. Write
\[
 P_K f=\Psi_K*f,\qquad \Psi_K(x)=K^{-3}\Psi(x/K).
\]
Thus $P_K$ keeps frequencies of size at most $2/K$.

\subsection{Two consequences of decoupling}
For later clarity we prove the estimates both for tubes and for
rectangular boxes of larger transverse width. Frequency variables
in $\R^3$ are denoted by $\zeta$.

\begin{lemma}\label{l:dec}
Suppose $R\ge 2$, $1\le K\le R^{1/4}$, $f=\sum_\tht f_\tht$,
$\|f_\tht\|_\infty\le C$, and the Fourier support of each
$f_\tht$ lies in
\[
 |\zeta|\le C,\qquad |\zeta\cdot\ga_\tht|\le C/R .
\]
\begin{enumerate}[(i)]
\item For directions separated by at least $c/R$,
\Be\label{e:tubehi}
 \|(I-P_K)f\|_6^6\lc K R^4\sum_\tht\|f_\tht\|_2^2 .
\Ee
\item Suppose in addition that
$|\zeta\cdot u_\tht|\le C/\sqrt R$ on each support, and the
directions are separated by at least $c/\sqrt R$. Then
\Be\label{e:platehi}
 \|(I-P_K)f\|_6^6\lc_\eps R^{1+\eps}K^3
                         \sum_\tht\|f_\tht\|_1 .
\Ee
\end{enumerate}
\end{lemma}

\begin{proof}
Use a smooth dyadic partition on $|\zeta|\asymp\sig$,
$c/K\le\sig\le C'$. The multipliers, including $I-P_K$, have
uniformly bounded convolution norms on $L_1$ and $L_\infty$.
We explain a support observation used in both cases. Suppose
\[
 |\zeta\cdot u_\tht|\lc\sig h,\qquad
 |\zeta\cdot\ga_\tht|\lc\sig h^2.
\]
Group the directions in consecutive intervals $J$ of length
comparable to $h$. At the center of $J$ the same bounds hold,
since the derivative of $\ga_\tht$ is $-u_\tht/\sqrt2$ and its
second derivative is bounded. After dilation by $1/\sig$ we
have \eqref{e:sector} or its reflection. In fact the component
along $n_\tht$ has size comparable to one for small $h$,
the transverse component is $O(h)$ and the other component is
$O(h^2)$. Squaring the spatial and time frequencies shows that
their squared lengths differ by $O(h^2)$. The two signs can be
separated by fixed smooth functions of the dilated time frequency.
For $h$ comparable to one no decoupling is necessary. Hence if
$g_J$ are the grouped pieces, \eqref{e:bd} and H\"older give
\Be\label{e:groups}
 \left\|\sum_J g_J\right\|_6^6
     \lc_\epsilon h^{-2-\epsilon}\sum_J\|g_J\|_6^6
             \quad(\epsilon>0),
\Ee
where we used $\#\{J\}\lc h^{-1}$ and decreased the exponent in
\eqref{e:bd}. Common dilations cancel on the two sides.

For (i), further divide according to
$|\zeta\cdot u_\tht|\asymp\sig h$ in dyadic steps from a constant
down to $h_0=(R\sig)^{-1/2}$, putting
$|\zeta\cdot u_\tht|\lc\sig h_0$ into the last piece.
A smooth cutoff in one linear coordinate acts by convolution
along a line with bounded total variation, uniformly in the
width. For a fixed $\sig,h$ we therefore have
$\|g_J\|_\infty\lc Rh$. At each frequency the multiplicity
within $J$ is at most $C/(\sig h)$. For $h>h_0$ the function
$\tht\mapsto\zeta\cdot\ga_\tht$ has derivative of modulus
comparable to $\sig h$ where the piece is supported.
This set splits into a bounded number of intervals of monotonicity
with that derivative bound, since the function is a constant plus
a sinusoid. The condition $|\zeta\cdot\ga_\tht|\lc1/R$ restricts
each interval to length $O((R\sig h)^{-1})$. At $h_0$ use
$Rh_0=1/(\sig h_0)$ directly within $J$. Plancherel gives
\[
 \sum_J\|g_J\|_2^2\lc(\sig h)^{-1}\sum_\tht\|f_\tht\|_2^2 .
\]
Use \eqref{e:groups} with $\epsilon=1/2$ and estimate four
factors in $L_\infty$. This bounds the sixth power for the piece by
\[
 C h^{-2-1/2}(Rh)^4(\sig h)^{-1}\sum_\tht\|f_\tht\|_2^2
     =C R^4 h^{1/2}\sig^{-1}\sum_\tht\|f_\tht\|_2^2 .
\]
Sum the sixth roots in $h$ and then in $\sig$ to get
\eqref{e:tubehi}.

For (ii) take $h=(\sig\sqrt R)^{-1}$ up to fixed factors.
Then $(R\sig)^{-1}\lc h^2$. Each group contains at most
$C/\sig$ directions, so that
\[
 \|g_J\|_\infty\lc\sig^{-1},\qquad
 \sum_J\|g_J\|_1\lc\sum_\tht\|f_\tht\|_1 .
\]
Using five factors in $L_\infty$ in \eqref{e:groups} gives
$C_\eps R^{1+\eps}\sig^{-3}\sum_\tht\|f_\tht\|_1$.
Summation of the sixth roots proves \eqref{e:platehi}.
\end{proof}

Here are two elementary observations about localization. If $g$
has Fourier support in a fixed ball and $\mu$ is a finite positive
measure in $\R^3$, then
\Be\label{e:reproduce-measure}
 \int |g|^6\dd\mu\lc\sup_x\mu(B(x,1))\,\|g\|_6^6 .
\Ee
Indeed, as in the proof of \eqref{e:short},
$|g(x)|^6\lc\int|g(z)|^6(1+|x-z|)^{-8}\dd z$.
For fixed $z$, cover $|x-z|\le2^j$ by $O(2^{3j})$ unit balls.
Summation gives the result after integration in $x$ against $\mu$.

We will use nonnegative Schwartz functions adapted to rectangular
boxes $B$ of side lengths $l_1,l_2,l_3$. Translate, rotate and
dilate a fixed nonnegative band-limited Schwartz function bounded
below by one on a sufficiently large fixed cube. Such a function
is obtained by squaring the modulus of a band-limited function
nonzero at the origin and rescaling. Denote the result by $w_B$.
Its Fourier support is in the centered dual box of side lengths
$C/l_i$. The sum over any subset of a rectangular grid of translates
is bounded, by rapid decay in grid coordinates. For $x\in\R^3$
we have
\Be\label{e:boxsmooth}
 |P_K w_B(x)|\lc_M
 \prod_{i=1}^3\min(1,l_i/K)
 \sum_{j\ge0}2^{-jM}
        \ind_{\{\,2^j B\ \text{meets } B(x,2^jK)\,\}} .
\Ee
To see this, majorize $w_B$ by a sum of indicators of $2^l B$
with coefficients $C_N2^{-lN}$ and $|\Psi_K|$ by a corresponding
sum for balls of radius $2^m K$ with coefficients
$C_N K^{-3}2^{-mN}$. The intersection volume is at most
$C2^{3\max(l,m)}\prod_i\min(l_i,K)$. Group by $j=\max(l,m)$
and take $N>M+5$.

\subsection{A projection estimate with a density constant}
The following quantitative form of a projection estimate will
allow the density constant to vary with the resolution. We give
a proof using the high and low frequency argument for restricted
projections in \cite{GGGHMW}.

\begin{lemma}\label{l:projection}
Let $0<\delta<1/2$ and let $\nu$ be a probability measure in
a fixed ball in $\R^3$. Suppose that $D\ge1$ and
\Be\label{e:frost}
 \nu(B(x,s))\le D s^2,\qquad \delta\le s\le1.
\Ee
For $0<\epsilon<1$ and $C_0$ fixed, the set of $(x,\tht)$ for
which
\Be\label{e:projectexception}
 \nu\{x':|\Pi_\tht(x'-x)|\le C_0\delta\}
                   > D\delta^{2-\epsilon}
\Ee
has $\nu\times d\tht$ measure at most $C_\epsilon\delta^{c_\epsilon}$
with $c_\epsilon>0$ independent of $D$. For $0<\epsilon\le1/3$
we may take $c_\epsilon=\epsilon^3/64$.
\end{lemma}

\begin{proof}
We may increase $C_0$ to be at least one. Put $b=2-\epsilon/2$.
For a pair in \eqref{e:projectexception} maximize
\[
 s^{-b}\nu\{x':|\Pi_\tht(x'-x)|\le s\}
\]
over dyadic $s$ from the least dyadic number $\ge C_0\delta$
to a fixed number covering the projection of the whole support.
In case of equality take the least maximizing $s$. If the
maximizing scale is $1/R$ and the maximum is in $[F,2F)$,
$F$ dyadic, then
\Be\label{e:maxproj}
 R^b\ge F\gc D\delta^{-\epsilon/2},\qquad R\le\delta^{-1}.
\Ee
It suffices to bound the measure $m$ of one such class, as
there are $O((1+\log(1/\delta))^2)$ choices. We may suppose
$\delta$ sufficiently small. Dilate the original ball by $R$
and denote by $\nu_R$ the image probability measure.
At a selected pair the projected mass within distance one is
at least $F R^{-b}$. The projected mass within any distance
$B\ge1$ is at most $C F (B/R)^b$, by maximality and rounding
up to the next dyadic scale.

Choose an equally spaced angular grid of mesh comparable to
$1/R$. By averaging a common rotation of the grid we can arrange
that the sum over its directions of the masses of the selected
sections is at least $c Rm$. For each grid direction tile
$\ga_\tht^\perp$ by unit squares. Use those containing projections
of selected points, and over them take tubes parallel to
$\ga_\tht$ of length $C R$ covering the dilated ball in that
coordinate. A fixed enlargement of each tube has mass at least
$F R^{-b}$. Enlargements of tubes of one direction have bounded
overlap, so there are at most $C R^b/F$ tubes per direction.
Moreover at most $C B^b$ tubes of that direction have bases
meeting any disk of radius $B\ge1$. In fact choose a selected
point from one such tube. The enlarged bases all lie within
distance $C'B$ of its projection. Divide the preceding upper
bound for the projected mass by $F R^{-b}$, using bounded overlap.
This is where the maximum over scales is used.

For each direction take $f_\tht$ to be the sum of the functions
$w_B$ for its tubes, and let $f=\sum_\tht f_\tht$.
The preceding choice and the bounds for grid translates give
\[
 \int f\dd\nu_R\gc Rm,\qquad
 \|f_\tht\|_\infty\lc1,\qquad
 \sum_\tht\|f_\tht\|_2^2\lc R^{2+b}/F .
\]
Let $K=R^{\epsilon/4}$. By \eqref{e:boxsmooth} and the disk
count the contribution to $\|P_K f\|_\infty$ of one direction
is at most $C K^{-2}K^b$. Indeed the bases at level $j$ meet
a disk of radius $C2^jK$, giving an additional factor $O(2^{jb})$
absorbed by the summation. For the high frequencies use
\eqref{e:reproduce-measure}, \eqref{e:frost} at $1/R$ and
\eqref{e:tubehi}. This gives
\[
 \int |(I-P_K)f|^6\dd\nu_R
    \lc D R^{-2} K R^4 R^{2+b}/F .
\]
By H\"older's inequality and the fact that $\nu_R$ is a probability,
\[
 m\lc K^{b-2}+\left(\frac D F K R^{b-2}\right)^{1/6}.
\]
Both terms are bounded by a negative power of $R$, since $D/F$
is bounded and $K R^{b-2}=R^{-\epsilon/4}$. By
\eqref{e:maxproj}, $R\gc\delta^{-\epsilon/(2b)}$.
Decreasing the resulting exponent to absorb the number of classes
proves the assertion. More precisely, for $\epsilon\le1/3$ the
two terms are $O_\epsilon(R^{-\epsilon^2/8})$, since
$\epsilon/24\ge\epsilon^2/8$. As $R\gc\delta^{-\epsilon/4}$,
one class has measure at most $C_\epsilon\delta^{\epsilon^3/32}$.
The stated power follows on summing over the classes.
\end{proof}

\section{A matching estimate}\label{s:match}

The vertices to be counted are pairs consisting of a parameter
and a direction. In particular the same parameter can occur in
many edges of a matching, provided the directions are distinct.

\begin{proposition}\label{p:match}
For a fixed $C_0\ge1$ there are $\eta_0,c_*>0$ with the following
property. Let $H\ge2$ and let $\mathcal X,\mathcal Y$ be two
sets of at most $H^{1+\eta_0}$ points each in $B(0,C_0 H)$
in $\R^3$. Let $\Theta\subset S^1$ have separation at least
$H^{-1/2-\eta_0}$. Join $(P,\tht)$ on the left to $(Q,\tht)$
on the right only if
\Be\label{e:edge}
 \begin{split}
 |P-Q|&\ge H^{1-\eta_0},\qquad
     |\pi_\tht(P-Q)|\le H^{\eta_0},\\
 |(P-Q)\cdot u_\tht|&\le H^{1/2+\eta_0}.
 \end{split}
\Ee
If $\mathcal M$ is a set of edges with no common vertices, then
\Be\label{e:match}
 \#\mathcal M\lc(\#\mathcal X+\#\mathcal Y)H^{1/2-c_*}.
\Ee
No separation of points within either set is required. One
may take $\eta_0=c_*=10^{-20}$.
\end{proposition}

\begin{proof}
We keep track of the losses in the argument. Put
\[
 d=10^{-4},\qquad a=10^{-20},\qquad
 \mathcal R=\{jd:j\in\Z,\ 0\le j\le5000\}\cup\{0.55\}.
\]
We shall prove the assertion with $\eta_0=c_*=a$.
These exponents are chosen for convenience. The constants in
the proof are allowed to depend on $C_0$. We may assume $H$
sufficiently large since for bounded $H$ we can use angular
separation. Write $N=\max(\#\mathcal X,\#\mathcal Y)>0$.
Suppose, to the contrary, that
\Be\label{e:many}
              \#\mathcal M\ge N H^{1/2-a},\qquad N\le H^{1+a}.
\Ee

\medskip
\noindent{\it Occupied cubes.}
Normalize the points by division by $H$.
For $s\in\mathcal R$ take a dyadic grid of side
$2^{-\lfloor s\log_2 H\rfloor}$ in the normalized variables.
These grids are nested. A vertex consists of a point and a
direction. In the cube counts below we count the point only
once, irrespective of its directions. For each of the two
points of an edge record at each scale the dyadic range of the
number of points of its original set in its cube. Keep a largest class of edges with
both records fixed. The number of classes is at most
$(C\log(2H))^{2\#\mathcal R}\le H^a$ once $H$ is sufficiently
large, since $\mathcal R$ is fixed. Thus at least $NH^{1/2-2a}$
edges remain. Each point occurs with at most $C H^{1/2+a}$
directions, so at least $c N H^{-3a}$ distinct points on each
side remain.

For $i=X,Y$ let $m_i(s)$ be the lower end of the recorded
range and $L_i(s)$ the number of cubes occupied by the retained
points on that side. Thus
\Be\label{e:occupancy}
 c H^{-3a}N/m_i(s)\le L_i(s)\le N/m_i(s).
\Ee
The upper bound counts original points and the lower bound uses
the fact that a cube contains at most $2m_i(s)$ retained points.
Define
\[
 D(s)=H^{2s}\frac{\max(m_X(s),m_Y(s))}{N},\qquad
 D_{\le v}=\max\big(\{1\}\cup\{D(s):s\in\mathcal R,\ s\le v\}\big).
\]
Thus $D(s)$ measures the largest of the two recorded masses,
relative to the square of the side. It is essential to control
this ratio also at scales coarser than $s$. We shall prove,
for each positive $s\in\mathcal R$,
\Be\label{e:bootstrap}
 D(s)\le H^{4d}D_{\le0.9s}\max(1,H^{s-1/2}).
\Ee
Here the last factor records the change in the number of
available directions as $H^s$ passes $\sqrt H$. To see the point
of this inequality, observe that it bounds the density at $s$ by
densities at scales up to $0.9s$. Up to $s=1/2$ we can iterate
with very little loss. At $s=0.55$ the last factor is $H^{0.05}$,
whereas even one point in a cube forces $D(s)\ge H^{0.1-a}$.

\medskip
\noindent{\it Choice of directions.}
Fix $s$ and, interchanging the sides if necessary, assume
$m_Y(s)\ge m_X(s)$. In this proof write $L_i=L_i(s)$ and put
\[
 R=H^s,\qquad K=R^{1/10},\qquad \delta=K/R .
\]
For this $s$ start with the entire class selected above.
All further selections depend on $s$ and leave the recorded
numbers $m_i(t)$ and $L_i(t)$ unchanged. In each
occupied cube choose one retained point as its representative. Let $\nu$ be the uniform probability on the
$Y$ representatives in the normalized variables. If $t\le s$
belongs to $\mathcal R$, any occupied ancestor at $t$ contains at
most $2m_Y(t)/m_Y(s)$ such representatives. Indeed the distinct
descendants each contain at least $m_Y(s)$ original points and
these all lie in the ancestor. This argument needs no lower
bound for the number left in a cube after selection.
For $\delta\le h\le1$, round $\log_H(1/h)$ down to a multiple
$t$ of $d$. We have $t\le0.9s\le0.495<1/2$. A ball of radius
$h$ meets a bounded number of the cubes at $t$, and
$H^{-t}\le H^d h$. By \eqref{e:occupancy},
\Be\label{e:ancestor}
 \nu(B(x,h))\le C H^{2d+3a}D_{\le0.9s}\,h^2 .
\Ee
Dilate the normalized variables by $R$ so that the cubes at $s$
now have side between one and two. Denote the dilated measure
by $\nu_R$. By Lemma~\ref{l:projection}, except on a set of
$\nu_R\times d\tht$ measure at most $H^{-100a}$, we have
\Be\label{e:goodprojection}
 \nu_R\{y':|\Pi_\tht(y'-y)|\le C_1 K\}
        \le H^{3d} D_{\le0.9s}(K/R)^2=:B_s .
\Ee
Indeed apply the lemma to $\nu$ with $\epsilon=d$, then dilate
by $R$. Since $d\le s\le0.55$, the exceptional measure is at
most
\[
 C_d\delta^{d^3/64}=C_d H^{-0.9s d^3/64}\le H^{-100a},
\]
using $0.9d^4/64>100a$. The coefficient on the right of
\eqref{e:ancestor} is multiplied by $\delta^{-d}=H^{0.9s d}$.
Since $2d+3a+0.495d<3d$, this gives \eqref{e:goodprojection}.
The fixed constant $C_1$ can be taken as large as needed below.

Partition the circle into intervals of length comparable to
$R^{-1/2}$. Choose one direction in the middle half of each
interval $J$. We may arrange that at most
$C L_Y\sqrt R\,H^{-100a}$ pairs of a $Y$ representative and an
interval fail \eqref{e:goodprojection} at its chosen direction.
This follows by averaging the choices over the middle halves.
We use the same direction for all points of the interval.
Discard an edge if the representative of its $Y$ cube fails
this test for the interval containing the direction of the edge.
A point has at most
\Be\label{e:windowdegree}
 C H^a\sqrt{H/R}
\Ee
edges in one interval by separation and the matching condition.
Each occupied $Y$ cube contains at most $2m_Y(s)$ points.
Thus at most
\[
 C L_Y\sqrt R\,H^{-100a}\,m_Y(s)H^a\sqrt{H/R}
        \le C N H^{1/2-99a}
\]
edges have been discarded. At least $NH^{1/2-2a}/2$ remain.
This averaging step is needed since the
directions of the original matching need not sample the exceptional
set with its arc length measure.

\medskip
\noindent{\it Rectangular boxes.}
For each chosen direction $\tht$ use a grid of boxes with sides
$R,\sqrt R,1$ along $\ga_\tht,u_\tht,n_\tht$, respectively.
For an edge with direction in the interval of $\tht$, the box
containing its $X$ representative, enlarged by a fixed factor,
contains its $Y$ representative. Indeed, in the variables dilated
by $R/H$ from the original ones, the normal component is bounded
by a constant times
\[
 (R/H)\big(H^a+R^{-1/2}H^{1/2+a}+R^{-1}H\big)\lc 1
\]
by Taylor's formula in angle and \eqref{e:edge}. Similarly the
transverse component is bounded by
\[
 C(R/H)(H^{1/2+a}+H/\sqrt R)\lc\sqrt R.
\]
Moving the two points to their representatives changes each
coordinate by $O(1)$.

For a fixed point of $\mathcal X$ the number of edges to any one $Y$
cube, over all directions, is at most
\Be\label{e:onecubedegree}
 C H^{3a}(1+\sqrt H/R).
\Ee
In the original coordinates write $P-Q=(v,t)$. By
\eqref{e:edge}, $|v|\gc H^{1-a}$, since $|t|\le|v|+H^a$.
The direction must be within $C H^{-1/2+2a}$ of one of
$\pm v/|v|$. Moving $Q$ within its cube changes $v/|v|$ by at
most $C H^a/R$. Divide the sum of these widths by
$H^{-1/2-a}$ and use the matching condition to obtain
\eqref{e:onecubedegree}.

There are at most $C N\sqrt R$ combinations of a point of
$\mathcal X$ and an interval. If $M'$ is the current number of
edges, retain the combinations incident to at least
$M'/(2C N\sqrt R)$ edges. They account for at
least half the edges. By \eqref{e:windowdegree} they give at least
$c N\sqrt R H^{-3a}$ combinations, hence at least
$c' L_X\sqrt R H^{-3a}$ distinct combinations of an $X$ cube and
an interval. Call the corresponding boxes of the grids rich,
counting each box only once per direction. By \eqref{e:onecubedegree}
each rich box in its fixed enlargement contains at least
\Be\label{e:mu}
 \mu=c H^{-5a}\min(\sqrt R,\sqrt{H/R})
\Ee
distinct $Y$ representatives satisfying \eqref{e:goodprojection}
at the chosen direction. In fact divide the lower bound
$c' H^{-2a}\sqrt{H/R}$ for the number of edges by
\eqref{e:onecubedegree}. Fixed enlargements have bounded overlap
for a single direction. Thus the total number of rich boxes is
at most $C\sqrt R L_Y/\mu$.

Take $f_\tht$ to be the sum of $w_B$ for the rich boxes of
that direction, using a fixed enlargement on which $w_B\ge1$.
Put $f=\sum f_\tht$ and let $\nu_X$ be the uniform probability
on the $X$ representatives in the dilated variables. We have
\Be\label{e:richbounds}
 \int f\dd\nu_X\gc \sqrt R H^{-3a},\quad
 \sum_\tht\|f_\tht\|_1\lc R^2 L_Y/\mu,\quad
 \sup_x\nu_X(B(x,1))\lc L_X^{-1}.
\Ee
The last assertion uses one point per cube. From
\eqref{e:reproduce-measure}, \eqref{e:platehi} and
\eqref{e:occupancy} it follows that
\[
 \frac1{R^3}\int |(I-P_K)f|^6\dd\nu_X
 \lc_a R^a\frac{K^3 L_Y}{\mu L_X}
 \lc_a H^{4a}\frac{K^3}{\mu}.
\]
Here we used $\eps=a$ in \eqref{e:platehi} and
$L_Y/L_X\lc H^{3a}$ since $m_Y(s)\ge m_X(s)$.
For $s\le1/2$ the last bound is $C_a H^{9a-s/5}$.
For $s=0.55$ it is $C_a H^{9a-0.06}$, since
$K^3=H^{0.165}$ and $\sqrt{H/R}=H^{0.225}$.
Both bounds are $o(H^{-18a})$ since $s\ge d$.
Thus by H\"older's inequality and \eqref{e:richbounds},
\Be\label{e:lowneeded}
 \|P_K f\|_\infty\gc\sqrt R H^{-3a}.
\Ee

It remains to bound the left side from above. For a fixed
direction consider first the boxes meeting a ball of radius
$K$. The projections of their fixed enlargements onto
$\ga_\tht^\perp$ lie in a rectangle of sides $O(K),O(\sqrt R)$.
Cover it by $O(\sqrt R/K)$ disks of radius $K$. In any disk
containing a good $Y$ representative use that representative
as center and double the radius. By \eqref{e:goodprojection}
the number of good representatives there is at most $B_s L_Y$.
Bounded overlap and \eqref{e:mu} bound the number of boxes by
\[
 C\frac{\sqrt R}{K}\frac{B_s L_Y}{\mu}.
\]
For boxes whose $2^j$ dilates meet the ball of radius $2^jK$,
the rectangle has both sides enlarged by $O(2^j)$ and the disk
count increases by at most $C2^{2j}$. We still count representatives
in the original fixed enlargements, with bounded overlap.
By \eqref{e:boxsmooth}, each direction therefore contributes at
most $C\sqrt R B_s L_Y/(K^2\mu)$ to the supremum. Sum over
$O(\sqrt R)$ directions and compare with \eqref{e:lowneeded}.
We obtain
\[
 H^{-3a}\le C\frac{\sqrt R}{\mu}\frac{L_Y}{R^2}
                   H^{3d}D_{\le0.9s}.
\]
Now $L_Y/R^2\le1/D(s)$ and
$\sqrt R/\mu\lc H^{5a}\max(1,H^{s-1/2})$ by \eqref{e:mu}.
Since $3d+8a<4d$, this proves \eqref{e:bootstrap} for large $H$.

\medskip
\noindent{\it The last scale.}
Since $D(0)\le1$, taking the maximum in \eqref{e:bootstrap}
gives
\[
 D_{\le v}\le H^{4d}D_{\le0.9v}\qquad (0\le v\le1/2).
\]
After $90$ steps starting at $1/2$ the argument is less than
$d$. As $0.9\cdot0.55<1/2$, it follows that
\[
 D_{\le1/2}\le H^{360d},\qquad
 D(0.55)\le H^{0.05+364d}=H^{0.0864}.
\]
On the other hand $m_X(0.55),m_Y(0.55)\ge1$ and $N\le H^{1+a}$,
so $D(0.55)\ge H^{0.1-a}$. This contradiction proves
\eqref{e:match}. Stopping the argument at $s=1/2$ would give
no contradiction.
\end{proof}

\section{Contact with circles of much larger radii}\label{s:contact}

Suppose a large circle looks like a line in a given square.
We can record this line by its unit normal $\om$ and its signed
distance $s$ from the center of the square. A smaller circle
with parameter $Q$ in the corresponding coordinates has support
function $\pi_\om Q$. Thus we need to count directions for
which this function takes prescribed approximate values.
The count will be linear in the size of the list of prescriptions.

\begin{lemma}\label{l:mean}
Let $\mathcal X\subset B(0,C T)\subset\R^3$ be a set of $N$
points and suppose
\Be\label{e:linear-density}
 \#(\mathcal X\cap B(x,h))\le C D h,\qquad 1\le h\le C' T,
\Ee
where $T\ge2$, $D\ge1$ and $C'$ is large enough to cover the
set. For $1\le h\le T$ put
\[
 m_h(Q,\om)=\#\{Q'\in\mathcal X:|\pi_\om(Q'-Q)|\le h\}.
\]
Then
\Be\label{e:mean}
 \int_{S^1}\sum_{Q\in\mathcal X}m_h(Q,\om)^{1/3}\dd\om
        \lc_\eps T^\eps N(Dh)^{1/3}.
\Ee
\end{lemma}

\begin{proof}
Choose a nonnegative band-limited Schwartz function $\psi$ on
$\R$ which is at least one on $[-2,2]$, and put
\[
 g_h(\om,t)=\sum_Q\psi((t-\pi_\om Q)/h).
\]
When $|t-\pi_\om Q|\le h$, $g_h(\om,t)\ge m_h(Q,\om)$. The
number of $Q$ with this property is at most $g_h(\om,t)$.
Consequently the left side of \eqref{e:mean} times $2h$ is
bounded by $\|g_h\|_{4/3}^{4/3}$.

To estimate this norm let $\beta$ be a smooth compactly supported
function equal to one on a neighborhood of $\supp\wh\psi$ and
of zero. Take $l_0$ minimal with $2^{l_0}h\ge T$. Decompose
$\wh\psi(\rho)$ by inserting
\[
 1=\sum_{l=0}^{l_0-1}\big(\beta(2^l\rho)-\beta(2^{l+1}\rho)\big)
                  +\beta(2^{l_0}\rho)
 \quad\text{on }\supp\wh\psi .
\]
For $l<l_0$ the term of $g_h$ is
$2^{-l}\sum_Q \phi_l((t-\pi_\om Q)/h_l)$ with $h_l=2^lh$ and
\[
 \wh\phi_l(\rho)=\wh\psi(2^{-l}\rho)\big(\beta(\rho)-\beta(2\rho)\big).
\]
These profiles satisfy the uniform condition in
Lemma~\ref{l:flat}. Color the points so that points of one color
are separated by at least $h_l$. A greedy choice uses at most
$C D h_l$ colors by \eqref{e:linear-density}. Divide the parameters
and $t$ by $h_l$, apply \eqref{e:flat} to each color and use
H\"older in the color index. The $4/3$ power is bounded by
\[
 C_\epsilon T^\epsilon 2^{-4l/3} h_l N (D h_l)^{1/3}
      = C_\epsilon T^\epsilon h N(Dh)^{1/3}.
\]
For the last term use the pointwise majorant
$C_M 2^{-l_0}N(1+|t|/T)^{-M}$ and $N\lc DT$. The same bound
follows. Apply the triangle inequality and absorb the logarithm
by taking $\epsilon<\eps$. This proves the lemma.
\end{proof}

\begin{proposition}\label{p:sites}
Assume \eqref{e:linear-density} with $D=T^{1/100}$.
Let $T^{0.49}\le A\le\sqrt T$ and let $\Theta$ be a
$c/A$-separated set on $S^1$. Given $B$ pairs
$(\om_j,s_j)\in S^1\times\R$, count $(Q,\tht)\in\mathcal X\times
\Theta$ once if for some $j$
\Be\label{e:hit}
 |\om_j-\tht|\le C_0/A,\qquad
             |\pi_{\om_j}Q-s_j|\le T^{1/10}.
\Ee
The number counted is at most $C A T^{-1/100}(N+B)$.
\end{proposition}

\begin{proof}
We may suppose $T$ large in terms of the fixed constants.
Let $n=\sqrt T$, $m=T^{1/10}$. Partition the circle into intervals
$J$ of length comparable to $m/n$. Each contains at most
$C Am/n$ grid directions. For each $J$ choose a common direction
$\om_J\in J$. Declare $(Q,J)$ bad if at either of the two scales
\[
 h_0=C_1 mn,\qquad h_1=C_2 m^2
\]
we have $m_h(Q,\om_J)>T^{1/20}h$. The constants $C_1,C_2$
will be fixed sufficiently large. By averaging each choice in
its interval, \eqref{e:mean} and Markov's inequality show that
the number of grid pairs in the bad combinations can be made
at most
\[
 C_\eps A N T^{\eps+(1/100-1/20)/3}
       \lc A N T^{-1/100}
\]
by taking $\eps<1/300$. Indeed the mean in $J$ brings a factor
$O(n/m)$, canceled by the length factor in the grid count.

In a fixed interval $J$ sort the good $Q$ by intervals $I$ of
length $mn$ for the value $\pi_{\om_J}Q$. The number $N_I$ in
one such interval is at most $C T^{1/20}mn$ by the first test,
using any one good point in the interval. The entries of the list
which can occur in \eqref{e:hit} for this box have
$\om_j$ in a fixed enlargement of $J$ and $s_j$ in a fixed
enlargement of $I$, since $|\partial_\om \pi_\om Q|\lc T$.
Denote their number by $b_{J,I}$. We have
$\sum_{J,I}b_{J,I}\lc B$.

Two entries whose directions are at least $1/A$ apart can occur
together for at most $C T^{1/20}m^2$ of the good $Q$ in this box.
Indeed, if $Q,Q'$ both use these entries, then
$g(\alpha)=\pi_{\om(\alpha)}(Q-Q')$ has modulus at most $2m$ at
the two angles, and $|g''|\lc T$. Interpolate linearly at the two
angles and evaluate at the angle of $\om_J$, allowing extrapolation.
More explicitly, if $a,b$ are the two angles and $x$ is the
angle of $\om_J$ in a common interval of length $O(m/n)$,
then
\[
 g(x)=\frac{b-x}{b-a}g(a)+\frac{x-a}{b-a}g(b)
                       +\frac{g''(\xi)}2(x-a)(x-b)
\]
for some $\xi$ between the extreme angles, with the formula
immediate when $x=a$ or $b$. This follows from Rolle's theorem
applied twice to the difference from the interpolating quadratic.
The sum of the absolute values of the two linear coefficients is
$O(1+mA/n)$ and the error is at most $C T(m/n)^2$. Hence
\[
 |\pi_{\om_J}(Q-Q')|\lc m(1+mA/n)+T(m/n)^2\lc m^2.
\]
Take $C_2$ larger than the last constant and use the second
test at a good $Q$.

For each $Q$ choose one witnessing entry for each of its $k_Q$
counted grid directions in $J$. For a fixed witness only a bounded
number of these directions can have witnesses within $1/A$ of
it, by grid separation and \eqref{e:hit}. Thus for $k_Q$ above
a fixed constant there are at least $c k_Q^2$ pairs of witnesses
separated by $1/A$, with bounded repetition. Counting the pairs
first and applying Cauchy--Schwarz gives
\[
 \sum_{Q\ {\rm in\ box}} k_Q
 \lc N_I+(N_I T^{1/20}m^2)^{1/2} b_{J,I}
 \lc N_I+T^{1/20}m^{3/2}n^{1/2} b_{J,I}.
\]
Summing over $J,I$ gives $C(NT^{0.4}+BT^{0.45})$. Since
$A\ge T^{0.49}$, adding the bad combinations proves the proposition.
\end{proof}

\section{Combining sums in a parameter cube}\label{s:analysis}

For a function $f$ on $\R^2$ we identify its Fourier transform
with
\[
 g(\rho,\om)=\sqrt\rho\,\wh f(\rho\om),\qquad f=\mathscr R g .
\]
Thus $\mathscr R$ is an isometry from $L_2(d\rho\,d\om)$ to
$L_2(\R^2)$, with $\rho>0$. Write
\Be\label{e:polaratom}
 g_P[h](\rho,\om)=\sqrt r\, e(-\rho\pi_\om P)h(\rho,\om).
\Ee
All amplitudes $h$ are smooth and supported in a fixed positive
compact interval in $\rho$, with room for a small enlargement.
We use the following norms,
\begin{align*}
 B_j(A,h)&=\max_{a+b\le j} A^{-b}
                 \|\partial_\rho^a\partial_\om^b h\|_\infty,\\
 S_j(A,h)^2&=\sum_{a+b\le j} A^{-2b}
                 \|\partial_\rho^a\partial_\om^b h\|_2^2 .
\end{align*}
Both are nonincreasing in $A\ge1$.

\begin{lemma}\label{l:natural}
If $1\le A\le\sqrt r$ and $h$ is supported on an arc of length
at most $C/A$, then
\Be\label{e:natural}
 \|\mathscr R g_P[h]\|_1\lc (r/A) B_6(A,h).
\Ee
In particular the bound for the whole circle is
$C r B_6(\sqrt r,h)$.
\end{lemma}

\begin{proof}
Use a smooth partition into arcs of length comparable to $r^{-1/2}$.
The cutoffs have derivatives of order $b$ bounded by $C_b r^{b/2}$.
On one such arc about $\tht$, remove the translation phase
$e(-(y+r\tht)\cdot\xi)$ and set $u=\xi\cdot\tht$,
$v=\sqrt r\,\xi\cdot\tht^\perp$. On a sufficiently small arc
$u$ is bounded below by a positive constant. We have
\[
 r(|\xi|-\xi\cdot\tht)=\frac{v^2}{\sqrt{u^2+v^2/r}+u},
 \qquad \angle(\tht,\xi/|\xi|)=\arctan\frac{v}{\sqrt r\,u}.
\]
The remaining phase on the left has bounded derivatives in
$(u,v)$. Every derivative of positive order of the angle on
the right is $O_j(r^{-1/2})$.
The symbol after removing $\sqrt r$ has fixed compact support
and derivatives up to order six bounded by $C B_6(\sqrt r,h)$,
by the chain rule.
Its inverse transform is bounded by this quantity times
$C(1+|x|)^{-4}$ by integration by parts. Invertible linear changes
of frequency preserve the $L_1$ norm of the inverse transform.
There are $O(\sqrt r/A)$ arcs meeting the given arc and
$O(\sqrt r)$ in all. This proves both assertions.
\end{proof}

\subsection{The common change of variables}
Let a cube of side $H$ be partitioned into children $C$.
For now the sizes of the children are immaterial. Let $P_*=(y_*,r_*)$
be the center of the cube. For an angular scale $A$ choose real
smooth functions $\lambda_\tht$ with
\[
 \sum_\tht\lambda_\tht^2=1,\quad
 \supp\lambda_\tht\subset\{|\om-\tht|\le 2/A\},\quad
 |\partial_\om^l\lambda_\tht|\le C_l A^l
\]
on a maximal $A^{-1}$-separated grid. These are obtained by
normalizing bumps by the square root of the sum of their squares.
We take $A$ sufficiently large. In the chart facing $\tht$ write
\Be\label{e:chart}
 w=A\rho\,\om\cdot\tht^\perp,\qquad
 J_A(\rho,w)=\left(\rho\sqrt{1-w^2/(A^2\rho^2)}\right)^{-1}.
\Ee
Here $d\rho\,d\om=A^{-1}J_A\,d\rho\,dw$. Define
\[
 (\VV g)_\tht=\F^{-1}_{\rho,w}
  \big[A^{-1/2}J_A^{1/2}\lambda_\tht(\om)e(\rho\pi_\om P_*)
                                                g(\rho,\om)\big].
\]
The expression inside the transform is extended by zero off the
chart. This change of variables is common to all the children.
Plancherel and the sum of squares identity give
\Be\label{e:isometry}
 \VV^*\VV=I,\qquad \|\VV^*\|\le1
\Ee
on the corresponding Hilbert spaces. Explicitly, the adjoint
takes the forward transform in each component, evaluates it at
\eqref{e:chart}, multiplies by
$A^{1/2}J_A^{-1/2}\lambda_\tht e(-\rho\pi_\om P_*)$, and sums.

For $P$ in the cube put
\Be\label{e:centers}
 \beta_{P,\tht}=
     \big(\pi_\tht(P-P_*),\, (y-y_*)\cdot\tht^\perp/A\big).
\Ee
In these coordinates the exact phase identity is
\[
 \rho\pi_\om(P-P_*)=(\rho,w)\cdot\beta_{P,\tht}
                         +q_{P,\tht}(\rho,w),\qquad
 q_{P,\tht}=(y-y_*)\cdot\tht\,\rho
        \left(\sqrt{1-\frac{w^2}{A^2\rho^2}}-1\right).
\]
On the angular support every fixed derivative of $q_{P,\tht}$
is $O_j(H/A^2)$, by rationalizing the difference.
Thus with
\Be\label{e:window}
 v_\tht=J_A^{1/2}\lambda_\tht e(-q_{P,\tht})h
       \quad\text{in the variables }(\rho,w),
\Ee
we have
\[
 (\VV g_P[h])_\tht(u)=\sqrt{r/A}\,
                      \check v_\tht(u-\beta_{P,\tht}),\qquad u\in\R^2 .
\]
The functions $v_\tht$ have supports in a fixed compact region.
We suppress $P$ in this notation. In particular a small difference
between the centers in \eqref{e:centers} means simultaneous
smallness of a scalar projection and its first angular derivative
divided by $A$. These are precisely the last two quantities
in \eqref{e:edge}, with the appropriate change of scale.

\subsection{Multiplication after the change of variables}
Fix the constants of Proposition~\ref{p:match}, with $C_0$ large
enough for a translated unit cube, and decrease $\eta_0,c_*$
so that both are less than $1/10$. Choose
\Be\label{e:parameters}
 \begin{split}
 0<\kap&<\tfrac1{100}\min(\eta_0,c_*,1/100),\qquad
             0<\ga<\kap/100,\\
 j_0&=1000,\qquad J>10^4(j_0+10)/\kap,\quad J\in\Z,\\
 0<\tau&<\min(\ga/100,1/(1000J)).
 \end{split}
\Ee
In a step at side $H$ assume
\[
 H^{(1-\tau)/2}\le A\le\sqrt H,\qquad K=H^\kap .
\]
For each child and direction choose a bounded measurable set
$\Omega_{C,\tht}\subset\R^2$. The choice will be made below.
Let $\zeta$ be a nonnegative Schwartz function of integral one
on $\R^2$ with $\supp\wh\zeta\subset B(0,1)$ and put
\Be\label{e:deletion}
 b_{C,\tht}=1-\zeta_K*\ind_{\Omega_{C,\tht}},
                    \qquad \zeta_K(u)=K^{-2}\zeta(u/K).
\Ee
We have $0\le b_{C,\tht}\le1$ and
$\|\nabla b_{C,\tht}\|_\infty\lc K^{-1}$.
At distance at least $K^2$ from the complement of $\Omega_{C,\tht}$
the function is $O_M(K^{-M})$. At distance at least $K^2$ from
$\Omega_{C,\tht}$ the same holds for $1-b_{C,\tht}$.
These follow by integration of the tail of $\zeta$.

For sums $g_C$ over the children define the new sum by
\Be\label{e:merge}
 g_{\rm new}=\VV^*\left(\sum_C b_{C,\tht}(\VV g_C)_\tht\right)_\tht .
\Ee
We first describe the effect on one summand. This will also give
the bounds needed after many iterations.

\begin{lemma}\label{l:stability}
For $P$ in a child $C$ the operation
$\VV^*(b_{C,\tht}(\VV g_P[h])_\tht)_\tht$ gives $g_P[h']$.
The radial support of $h'$ is in the $K^{-1}$ neighborhood of
that of $h$, and
\Be\label{e:sbound}
 S_J(A,h')\le C_J(1+H/A^2)^{2J} S_J(A,h).
\Ee
Suppose $S_J(A,h)\le H^{1/10}$. Then
\Be\label{e:approx}
 \begin{split}
 h'&=m_P(\om)h+e_P,\qquad
 m_P(\om)=\sum_\tht\lambda_\tht(\om)^2 b_{C,\tht}(\beta_{P,\tht}),\\
 B_{j_0}(A,e_P)&\lc H^{-\kap/2}(1+\|h\|_\infty).
 \end{split}
\Ee
For each direction we also have
\Be\label{e:ap-tail}
 \|\ind_{\{|u|\ge K^2\}}\check v_\tht\|_2\lc H^{-40}.
\Ee
If the disk of radius $2K^2$ about $\beta_{P,\tht}$ is contained
in $\Omega_{C,\tht}$, the contribution of that direction to
$h'(\rho,\om)$ is bounded by $C H^{-40}$ for all $\rho,\om$.
\end{lemma}

\begin{proof}
In the variables $(\rho,w)$ let
\[
 M_\tht v=\F\big[b_{C,\tht}(\beta_{P,\tht}+\cdot)\check v\,\big].
\]
Removing the linear phase in \eqref{e:centers} and using the
adjoint formula gives
\Be\label{e:reassembly}
 h'=\sum_\tht J_A^{-1/2}\lambda_\tht e(q_{P,\tht})M_\tht v_\tht
\quad\text{at }w=A\rho\,\om\cdot\tht^\perp .
\Ee
Indeed \eqref{e:window} gives the translation by
$\beta_{P,\tht}$ in the $u$ plane. Moving that translation past
$b_{C,\tht}$ produces $b_{C,\tht}(\beta_{P,\tht}+\cdot)$, and
the adjoint removes the translation and the common phase.
The Fourier transform of the shifted multiplier is supported in
the ball of radius $K^{-1}$, including its point mass at zero.
This proves the support assertion. We use the formula on a
slightly larger fixed positive band and explain the total
enlargement in Section~\ref{s:glue}.

The operator $M_\tht$ is a contraction on $H^J(\R^2)$, the
$L_2$ Sobolev space, since it commutes with derivatives and has
multiplier bounded by one. On the angular support the coordinates
$(\rho,w)$ and $(\rho,A\angle(\tht,\om))$ have uniformly bounded
derivatives of transition in both directions, of every fixed
positive order. This follows directly from $w=A\rho\sin\alpha$
and $A\alpha=A\arcsin(w/(A\rho))$. The same is true of
$J_A^{\pm1/2}$ in these coordinates. The factors $e(\pm q_{P,\tht})$
cost at most $C_J(1+H/A^2)^J$ for derivatives up to order $J$.
The chain rule, the Jacobian and bounded overlap now give
\begin{align}
 A^{-1}\sum_\tht\|v_\tht\|_{H^J}^2
    &\lc_J(1+H/A^2)^{2J} S_J(A,h)^2,\label{e:windowsum}\\
 S_J(A,h')^2
    &\lc_J(1+H/A^2)^{2J} A^{-1}
                 \sum_\tht\|M_\tht v_\tht\|_{H^J}^2 .\notag
\end{align}
For the first bound one integrates the differentiated expression
on each enlarged arc, using $dw\asymp A\,d\om$ at fixed $\rho$.
For the second one differentiates only on the support of the
outer cutoff in \eqref{e:reassembly}, using the inverse Jacobian.
The zero extensions in \eqref{e:window} are smooth since the
cutoffs are interior to the charts. These two inequalities give
\eqref{e:sbound}.

We keep the cost of passing to a single arc. Under the additional
hypothesis, \eqref{e:windowsum} gives
\Be\label{e:single}
 \|v_\tht\|_{H^J}\lc_J A^{1/2}(1+H/A^2)^J H^{1/10}
                       \lc_J H^{1/2}.
\Ee
Also $\|v_\tht\|_2\lc\|h\|_\infty$ by the compact support.
To prove \eqref{e:approx}, replace $M_\tht$ by multiplication by
$b_{C,\tht}(\beta_{P,\tht})$. The error in $C^{j_0}$ on the chart
is bounded by
\[
 C K^{-1}\int(1+|u|)^{j_0+1}|\check v_\tht(u)|\dd u
       \lc K^{-1}\|v_\tht\|_{H^{j_0+3}},
\]
using the gradient bound in \eqref{e:deletion} and
Cauchy--Schwarz in two dimensions. By H\"older in the Fourier
integral for the Sobolev norm, with $\lambda=(j_0+3)/J$,
\[
 \|v_\tht\|_{H^{j_0+3}}
 \lc \|v_\tht\|_2^{1-\lambda}\|v_\tht\|_{H^J}^{\lambda}
 \lc_J (1+\|h\|_\infty) H^{\lambda/2}.
\]
Changing coordinates back costs at most
$C(1+H/A^2)^{j_0}\lc H^{j_0\tau}$ in the normalized norm.
By \eqref{e:parameters}, $\lambda/2+j_0\tau<\kap/2$.
For the constant multiplier the phases and Jacobians in
\eqref{e:reassembly} cancel. This proves \eqref{e:approx}.

Finally the $L_2$ norm in \eqref{e:ap-tail} is at most
$C K^{-2J}\|v_\tht\|_{H^J}$, proving that bound. For the last
assertion the multiplier in $M_\tht$ is $O_M(K^{-M})$ on
$|u|\le K^2$. The supremum of $|M_\tht v_\tht|$ is therefore
at most
\[
 C_M K^{2-M}\|v_\tht\|_2+
         C_J K^{-2(J-1)}\|v_\tht\|_{H^J},
\]
by Cauchy--Schwarz inside and outside the disk. Take $M$ sufficiently
large and use \eqref{e:single}. The other factors in
\eqref{e:reassembly} are bounded, proving the result.
\end{proof}

\subsection{Choosing the sets in the transformed plane}
Suppose that the parent contains $N_H\le H^{1+\eta_0}$
parameters and that
\Be\label{e:children}
 |P-Q|\ge H^{1-4\ga}\quad
       \text{if $P,Q$ belong to different children}.
\Ee
For each $\tht$ tile the $u$ plane by squares $q$ of side $K^2$.
For $100q$ count the centers $\beta_{P,\tht}$, with multiplicity,
according to the child containing $P$. If there are any centers,
choose a child with the largest number. For every other child add
$10q$ to $\Omega_{C,\tht}$. Start with empty sets and take unions.
Squares with no centers in $100q$ make no additions. We will
occasionally add further squares to all the sets at a given
direction.

For the initial choice, the number of pairs $(P,\tht)$ whose
center is within distance $K^2$ of its own deletion set is at most
\Be\label{e:losers}
 C N_H H^{1/2-c_*}.
\Ee
Here and below the deletion set of $P$ is the one for its child.
To verify this, let $n$ and $n_*$ be the total and the largest
count in $100q$. Connect every two members coming from different
children. A maximal matching in this graph has at least
$(n-n_*)/2$ edges, since the unmatched members all lie in one
child. Each edge satisfies \eqref{e:edge}, by \eqref{e:children}
and
\[
 |\pi_\tht(P-Q)|\lc K^2,\qquad
 |(P-Q)\cdot u_\tht|\lc AK^2 .
\]
The constants are absorbed by \eqref{e:parameters} for $H$ large.
Each vertex occurs in a bounded number of the enlarged squares.
Thus the union of these matchings, retaining multiplicities, has
bounded degree. Selecting an edge and deleting the edges incident
to either of its ends gives a matching of at least a fixed
fraction of all the edges. Orient them arbitrarily and use two
copies of the parent set translated by $-P_*$ in
Proposition~\ref{p:match}. It follows that the sum of $n-n_*$
over all squares and directions is bounded by \eqref{e:losers}.
Any pair being counted belongs to the unchosen part of some
$100q$, proving our assertion.

For each child write $g_C=\sum_{P\in C}g_P[h_P]$, where
$S_J(A,h_P)\le H^{1/10}$. We claim that with the initial choice
or with any further additions to the deletion sets,
\Be\label{e:energy}
 \|g_{\rm new}\|_2^2\le(1+H^{-2})\sum_C\|g_C\|_2^2
                           +C H^{-10}\sum_P r .
\Ee
In the space of the components of $\VV$, restrict on each square
$q$ to the term of the chosen child, or to zero if there is none.
Its squared norm over all squares and directions is at most
$\sum_C\|g_C\|_2^2$, since $|b_{C,\tht}|\le1$ and
\eqref{e:isometry} holds. Consider the other terms. For a given
parameter in an unchosen child its center is either in $100q$,
in which case $b_{C,\tht}=O_M(K^{-M})$ on $q$ by the inclusion of
$10q$, or farther than $K^2$ from $q$. In the second case we use
\eqref{e:ap-tail}. For each parameter and direction sum the
squared tails over the disjoint squares before summing in the
parameters. Including $\sqrt{r/A}$ and the $O(A)$ directions, the
error for one parameter has norm at most $C H^{-40}\sqrt r$
by \eqref{e:single} and \eqref{e:ap-tail}, taking $M$ large.
The whole error has norm at most
$C H^{-40}N_H^{1/2}(\sum_P r)^{1/2}$. Apply
$|a+b|^2\le(1+H^{-2})|a|^2+(1+H^2)|b|^2$
and $\|\VV^*\|\le1$. This proves \eqref{e:energy}.

Still assuming $S_J(A,h_P)\le H^{1/10}$, let $l_P$ count the
directions with $\dist(\beta_{P,\tht},\Omega_{C,\tht})\le K^2$,
including further additions. If $A\le\sqrt r$ and
$B_{j_0}(A,h_P)\le C_0$, then
\Be\label{e:price}
 \|\mathscr R(g_P[h_P]-g_P[h'_P])\|_1
          \lc_{C_0} r(H^{-\kap/2}+l_P/A).
\Ee
Use \eqref{e:approx} and Lemma~\ref{l:natural} for the error.
For $(1-m_P)h_P$ write $1-m_P$ as the sum of the squared cutoffs
times $1-b_{C,\tht}(\beta_{P,\tht})$. The bound per direction is
$C r/A$ by \eqref{e:natural}. For all but $l_P$ directions it
has the additional factor $C_M K^{-M}$. This proves
\eqref{e:price}.

\section{Summing over the cubes and the radii}\label{s:glue}

We give a precise form of the passage from local $L_2$ bounds to
a global one. We continue to use \eqref{e:parameters}. In particular
the order $J$ is fixed throughout.

\begin{proposition}\label{p:glue}
There are $\sigma,c>0$ with the following property. Fix $k$ and
dyadic numbers $X_1\le\cdots\le X_k$ with $X_1$ sufficiently large.
Let $\Pp=\bigcup_L S_L$ satisfy \eqref{e:density} with
$U\le X_1^\sigma$, and suppose $L\ge X_k^{20}$ for each nonempty
$S_L$. Put $M_0=\sum_{P\in\Pp}r$. There are a translate of the
dyadic grid and a common subset $\Pp'\subset\Pp$ such that
\Be\label{e:boundary}
 \sum_{P\notin\Pp'}r\lc_k X_1^{-c}M_0
\Ee
where the sum is in $\Pp$. For any $X$ among the $X_i$ and any
amplitudes $h_P$ on $\Pp'$ supported in a fixed positive compact
interval with $B_J(\sqrt X,h_P)\le1$, there are functions
$\wt g_P$ satisfying
\begin{align}
 \sum_{P\in\Pp'}\|\mathscr R(g_P[h_P]-\wt g_P)\|_1
      &\lc X^{-c}M_0,\label{e:globalone}\\
 \left\|\sum_{P\in\Pp'}\wt g_P\right\|_2^2
      &\lc M_0+\sum_L\sum_{\ell(Q)=X}
         \left\|\sum_{P\in Q\cap\Pp'\cap S_L}g_P[h_P]\right\|_2^2 .
                       \label{e:globaltwo}
\end{align}
The same conclusion, with constants adjusted, holds for a fixed
uniform bound in place of one.
\end{proposition}

\begin{proof}
We first arrange that distinct children satisfy \eqref{e:children}.
We then use the preceding construction within each group and
estimate the scalar products between groups.

\subsection{Groups of radii and the translated grid}
Take $\sigma<\min(\eta_0,1/100)/100$. Starting with
$2^{n_0}=X_k^{20}$ put
$n_{l+1}=\lceil(1+\tau/2)n_l\rceil$. Group the radii in
$[2^{n_l},2^{n_{l+1}})$ and call the upper endpoint $T$.
When $X_1$ is large, a group satisfies
\Be\label{e:group}
             T^{1-\tau}\le r<T.
\Ee
Split the groups into finitely many classes according to $l$
modulo an integer $b$ with $(1+\tau/2)^{b-1}\ge8$.
All later groups in the same class have radii $R\ge T^8$.
Work within one class until the final summation.

For each $X$ and each group choose nested dyadic sides
$H_0=X<H_1<\cdots<H_m=T$ with
\Be\label{e:ladder}
 H_j^{1-2\ga}\le H_{j-1}\le H_j^{1-\ga/2}.
\Ee
For example, divide the interval from $\log\log X$ to
$\log\log T$ into $\lceil\log(\log T/\log X)/\ga\rceil$ equal
parts. The length of the interval is at least $\log20$.
Before rounding, the ratios of consecutive logarithms, smaller
over larger, are between $e^{-\ga}$ and $e^{-0.9\ga}$.
Rounding the base two logarithms of the sides to integers gives
\eqref{e:ladder} for large $X_1$. Up to side $H$ there are at
most $C_\ga(1+\log\log H)$ levels.

Choose a common translation of all grids at random, uniformly
modulo the largest side being used. In each group and for all $X_i$
discard parameters within $H_{j-1}^{1-\ga}$ of the boundaries
of cubes of side $H_{j-1}$, $1\le j\le m$. For a given parameter
the probability at one step is $O(H_{j-1}^{-\ga})$. The sides
are distinct powers of two along a chain, so the sum of these
probabilities is at most $C k X_1^{-\ga}$. Averaging with weight
$r$ gives a translation and a common remaining set satisfying
\eqref{e:boundary} for $c\le\ga$. The choice is made before
any amplitudes are specified. Points in different children of an
$H$ cube are now separated by at least $H^{1-4\ga}$, by
\eqref{e:ladder}. This proves \eqref{e:children} at every step.

We check the cardinalities. In a group of upper endpoint $T$,
for $1\le h\le C T$ we have
\Be\label{e:groupdensity}
 \#\{P\text{ in the group in }B(x,h)\}
      \lc U T^\tau\log(2T)\,h .
\Ee
For a fixed $L$ use \eqref{e:density} if $h\le L$. For $h>L$
cover the part of the ball with $L\le r<2L$ by
$O((h/L)^2)$ balls of radius $L$, using the length $L$ in the
last coordinate. This costs $C U h^2/L\lc U T^\tau h$.
Sum over $L$ to prove \eqref{e:groupdensity}.
Since $U\le X_1^\sigma$, by increasing the lower bound on $X_1$
the coefficient of $h$ is at most
$T^{\min(\eta_0/2,1/100)}$ up to a fixed constant.
A parent of side $H<T$ has
$H\le T^{1-\ga/2}\ll T^{1-\tau}$, meets at most two dyadic
radius intervals and has at most $C U H$ points. Here one
may cover a cube of side $H$ by a bounded number of balls of
radius $H$. Thus each parent, including the top one, has at most
$H^{1+\eta_0}$ points. In particular the hypotheses used in
Section~\ref{s:analysis} are satisfied.

\subsection{Uniform control along a chain}
Fix $X$. Start with the sums in the $X$ cubes, then perform
\eqref{e:merge} at each successive side $H$ in \eqref{e:ladder}.
Take $A=\sqrt H$ if $H<T$ and $A=T^{(1-\tau)/2}$ if $H=T$.
Then $A\le\sqrt r$ for every parameter, including at the top.
Additional deletion sets at the last step will be given below.
The estimates of this subsection hold for every such choice.

Along a chain the radial enlargement is at most
$\sum_H H^{-\kap}\lc_\kap X^{-\kap}$, which is less than half
the distance of the original interval from zero if $X_1$ is large.
Successive values of $A$, including the initial $\sqrt X$, increase
by a factor of at least two, by \eqref{e:ladder} and $\tau<\ga/100$.
For an incoming amplitude at side $H$, monotonicity of $S_J$
and \eqref{e:sbound} give
\[
 S_J(A,h_P)\lc_J (1+\log H)^{C_{J,\ga}} \le H^{1/10}.
\]
Indeed all preceding steps have $H/A^2=1$, and the number of
steps is $O_\ga(1+\log\log H)$. This bound is only needed
\emph{before} the last step. In particular
\eqref{e:approx} and \eqref{e:energy} can be used throughout.

We next verify the low-order bounds with constants independent
of $T$. For one parameter let $h_j$ be its amplitude after the
$j$-th step and $A_j$ the corresponding value of $A$.
By \eqref{e:approx} we have
\[
 h_j=m_j h_{j-1}+e_j,\qquad 0\le m_j\le1,\qquad
 B_{j_0}(A_j,e_j)\lc H_j^{-\kap/2}(1+\|h_{j-1}\|_\infty).
\]
Here $m_j$ depends only on $\om$, and
$|\partial_\om^l m_j|\le C_l A_j^l$ for $1\le l\le j_0$,
by the formula in \eqref{e:approx}. First,
$1+\|h_j\|_\infty\le(1+C H_j^{-\kap/2})(1+\|h_{j-1}\|_\infty)$,
so these suprema are uniformly bounded. For every consecutive
product we have
\[
 \left\|\partial_\om^l\prod_{i=a}^j m_i\right\|_\infty
    \lc_l \left(\sum_{i=a}^j A_i\right)^l\lc_l A_j^l
      \qquad (1\le l\le j_0).
\]
The first inequality follows from the multinomial formula since
at most $l$ factors are differentiated and all the others are
bounded by one. Expanding $h_j$ as the initial term times the
product plus each error times the subsequent product, we obtain
\Be\label{e:uniform}
 B_{j_0}(A_j,h_j)\lc 1+\sum_{i\le j} H_i^{-\kap/2}\lc 1 .
\Ee
This argument avoids any power of $\log T$ in the final bound.
Denote the final summand by $\wt g_P=g_P[\wt h_P]$. In particular
$B_{j_0}(\sqrt r,\wt h_P)\lc1$.

For the initial deletion sets in Section~\ref{s:analysis},
\eqref{e:price} and \eqref{e:losers} show that the cost at each
parent below the top is bounded by
\[
 C (H^{-\kap/2}+H^{-c_*})\sum_{P\ {\rm in\ parent}}r .
\]
Here the radii in the parent are comparable, since their
differences are at most $H$. At the top the factor $H^{-c_*}$
is replaced by $T^{-c_*+3\tau/2}$. Indeed the ratio of the
radii costs at most $T^\tau$ and $\sqrt T/A=T^{\tau/2}$.
These costs sum to $C X^{-c} M_0$ for a fixed $c>0$, by
\eqref{e:parameters}. It remains to include the further deletions
and to bound scalar products between groups.

\subsection{Further deletions at the top}
In a top cube of side $T$ let $x_0$ be the center of its spatial
square. Write a small parameter as $(z,t)$ and put $Q=(z-x_0,t)$.
For every parameter $(Y,R)$ of \emph{all} later groups in the
same class for which
\[
 \big||x_0-Y|-R\big|\le 20 T
\]
include one pair in a list for this cube, namely
\Be\label{e:site}
 \om_j=(x_0-Y)/|x_0-Y|,\qquad s_j=R-|x_0-Y|.
\Ee
For each direction $\tht$ of the top step mark a center
$\beta_{P,\tht}$, $P=(z,t)$, if some entry satisfies
\Be\label{e:mark}
 |\tht-\om_j|\le 10/A,\qquad
                 |\pi_{\om_j}Q-s_j|\le T^{1/16}.
\Ee
If $q$ contains a marked center add $10q$ to the deletion sets
of \emph{all} the children for that direction. This leaves
\eqref{e:energy} valid.

We count all the centers within $K^2$ of the added squares.
For such a center and the marked center responsible for the square,
the difference of their two coordinates in \eqref{e:centers} is
$O(K^2)$. Thus the difference of their scalar projections at
$\tht$ is $O(K^2)$ and the difference of the angular derivatives
there is $O(AK^2)$. The second angular derivative of their
difference is $O(T)$. Taylor's formula gives
\[
 |\pi_{\om_j}(Q-Q')|\lc K^2+A K^2/A+T/A^2
                     \lc T^{2\kap}+T^\tau .
\]
Hence all these pairs satisfy \eqref{e:hit} for the same entry,
since $1/16<1/10$. By \eqref{e:groupdensity} and
Proposition~\ref{p:sites}, the number in the cube is at most
$C A T^{-1/100}(N+B)$, where $N$ is its number of small
parameters and $B$ the length of its list.

A fixed later circle occurs in at most $C R/T$ lists for this
group. Indeed the spatial squares lie in an annulus of area
$O(RT)$ and the radius interval of length at most $T$ meets at
most two grid intervals of side $T$. The extra cost in
\eqref{e:price} at this $T$ is therefore bounded by
\Be\label{e:extra}
 C T^{-1/100}\left(TN_T+\sum_{\rm later} R\right)
       \lc T^{-1/100+\tau} M_0 ,
\Ee
where $N_T$ is the number in the group. The cost per direction
is at most $C T/A$. In particular the term $TN_T$ has occurred
only once for the entire list. The endpoints $T$ are distinct
powers of two, all at least $X$, so these costs are summable
with bound $C X^{-c}M_0$. By reducing $c$ if necessary this
proves \eqref{e:globalone}.

One other consequence of \eqref{e:mark} is needed. At a given
angle $\om$, if every $\tht$ for which $\lambda_\tht(\om)\ne0$
is marked for $P$, then
\Be\label{e:small}
                  |\wt h_P(\rho,\om)|\lc T^{-40}
                         \quad\text{for all }\rho.
\Ee
Indeed a disk of radius $2K^2$ about a marked center is contained
in the added $10q$. Use the last assertion of
Lemma~\ref{l:stability} and the bounded overlap in
\eqref{e:reassembly}.

\subsection{The squared norm within one group}
Sum \eqref{e:energy} over the cubes of each side. Along a chain
the product of $1+H^{-2}$ is bounded and $\sum_H H^{-10}$
is bounded. Thus the sum of the squared norms of the top cubes
is bounded by a constant times the corresponding sum at $X$
plus $C\sum_{P\ {\rm in\ group}}r$.

We check that the top cubes can now be summed in space.
Cubes whose spatial centers are within $20T$ of one another
have bounded neighbor count, so use Cauchy--Schwarz for these
pairs. For all other pairs put $D=|y-y'|$ for the individual
centers. Then $D\gc T$ and $D\ge 2|r-r'|$. In the Cartesian
frequency variable the phase is
$(y-y')\cdot\xi+(r-r')|\xi|$ up to sign, with gradient of size
at least $D/2$. The density $d\rho\,d\om=d\xi/|\xi|$ is smooth
on the band. By \eqref{e:uniform} the derivatives of the
amplitude of order $l\le j_0$, after removing $\sqrt{rr'}$,
are bounded by $C_l T^{l/2}$. Integration by parts gives
\Be\label{e:offspace}
 |\inn{\wt g_P}{\wt g_{P'}}|
     \lc_l\sqrt{rr'}\,(\sqrt T/D)^l.
\Ee
In detail, for a phase $\Phi$ of gradient at least $cD$ and
higher derivatives $O_l(D)$ we transfer
$\nabla\Phi\cdot\nabla/(2\pi i|\nabla\Phi|^2)$ from
$e(\Phi)$ to the amplitude. Each resulting coefficient and its
fixed-order derivatives are $O_l(D^{-1})$. This proves the bound
by iteration. For one fixed $P$ the number of candidates in
a dyadic range $D\asymp D_0$ is at most
$C T^{1+\eta_0}(D_0/T)^2$, by covering with spatial squares of
side $T$. With $l=12$ the row sums of the normalized bound in
\eqref{e:offspace} are bounded. Use $2\sqrt{rr'}\le r+r'$ and
symmetry to obtain the desired estimate for the whole group.

\subsection{Scalar products between different groups}
Let $P=(z,t)$ be in the group with upper endpoint $T$ and
$P'=(Y,R)$ in any later group of its class. Then $R\ge T^8$.
Put
\[
 D=|z-Y|,\qquad \Delta=|R-t-D|.
\]
We claim that if $R/2\le D\le 2R$, then
\begin{align}
 |\inn{\wt g_P}{\wt g_{P'}}|
       &\lc \sqrt t\,(1+\Delta)^{-240},\label{e:contactdecay}\\
 |\inn{\wt g_P}{\wt g_{P'}}|
       &\lc \sqrt t\,T^{-12} .\label{e:contactsave}
\end{align}
We detail the proof since the constants here must be uniform in $R$.

Write $\om_*=(z-Y)/D$ and let $\alpha$ be the angle from $\om_*$
multiplied by $\sqrt D$. After removing the factor $\sqrt{Rt}$,
the scalar product has phase, up to sign,
\[
 \rho\,[R-t-D\cos(\alpha/\sqrt D)]
       =\rho\,[R-t-D+D(1-\cos(\alpha/\sqrt D))].
\]
Use a smooth cutoff on a fixed small arc about $\om_*$.
The Jacobian is $D^{-1/2}$ and all the required derivatives of
the amplitude in $\rho,\alpha$ are uniformly bounded by
\eqref{e:uniform}, since $\sqrt R/\sqrt D\lc1$. Off the arc,
the Cartesian phase gradient has size at least $cR$, as follows
by taking the length of $(Y-z)+(R-t)\om$. Thus $500$ integrations
as in \eqref{e:offspace} give $C\sqrt{Rt}\,R^{-250}$, which
suffices for both estimates.

On the small arc put $q(\alpha)=D(1-\cos(\alpha/\sqrt D))$.
Then $0\le q(\alpha)\le\alpha^2/2$ and
$|q'(\alpha)|\asymp|\alpha|$, with derivatives of order at least
two uniformly bounded. An integral over $|\alpha|\ge a\ge1$
with a smooth lower cutoff is bounded in the normalized variables
by $C_l a^{1-l}$ after $l$ integrations in $\alpha$.
Indeed, on $|\alpha|\asymp b\ge a$ the coefficient
$(2\pi i\rho q'(\alpha))^{-1}$ and its derivatives are $O_l(b^{-1})$.
The differentiated cutoff is bounded at every order, so the
integral is at most $C_l b^{1-l}$, which is summable for $l>1$.
For $\Delta\le 10$ this estimate and direct integration on
$|\alpha|\le2$ suffice. For $\Delta>10$, use a smooth cutoff
equal to one up to $|\alpha|=\sqrt\Delta/2$ and zero beyond
$\sqrt\Delta$. On its support the radial phase derivative has
modulus at least $\Delta/2$. Integrating $242$ times in $\rho$
gives at most $C\sqrt\Delta\,\Delta^{-242}$. On the complement
use the preceding angular estimate with $l=484$.
Restoring $\sqrt{Rt/D}\lc\sqrt t$ proves
\eqref{e:contactdecay}. All orders used are at most $j_0$.

If $\Delta>T^{1/20}$ we already have \eqref{e:contactsave}.
Otherwise $|D-R|\le 2T$ and the circle $(Y,R)$ occurs in the
list \eqref{e:site} of the cube containing $P$. For its entry,
Taylor's formula for distance gives
\[
 \begin{split}
 D&=|x_0-Y|+\om_j\cdot(z-x_0)+O(T^2/R),\\
 |\om_*-\om_j|&\lc T/R,\qquad
 |\pi_{\om_j}Q-s_j|\le T^{1/20}+C T^2/R\le T^{1/16}.
 \end{split}
\]
For every $|\alpha|\le2T$ we have
$|\om-\om_j|\le 2T/\sqrt D+C T/R<1/A$ for large $T$.
Every angular cutoff meeting this $\om$ has its center within
$3/A$ of $\om_j$ and hence is marked. The scalar condition is
evaluated at the fixed $\om_j$. Therefore \eqref{e:small} holds
throughout this region. A smooth cutoff equal to one on
$|\alpha|\le T$ and supported in $|\alpha|\le2T$ gives a
contribution at most $C\sqrt t\,T^{1-40}$. Outside use the
angular estimate with $l=16$. This proves \eqref{e:contactsave}.

Finally fix one large parameter $(Y,R)$ and sum over the entire
earlier group with upper endpoint $T$. A spatial square of side
$T$ contains at most $C T^{1+1/100}$ small parameters by
\eqref{e:groupdensity}. In $|D-R|\le4T$ there are $O(R/T)$ such
squares, so \eqref{e:contactsave} gives a sum at most
$C R T^{1/2+1/100-12}$. For $D\in[R/2,2R]$ and
$W\le|D-R|<2W$, $W\ge4T$ dyadic, at most $C RW/T^2$ squares
suffice. Here $\Delta\ge W/2$ and \eqref{e:contactdecay} gives
a sum at most
\[
 C (RW/T^2)T^{1+1/100}\sqrt T\, W^{-240}.
\]
For $D<R/2$ or $D>2R$ the full gradient has length at least
$c(R+D)$. On $R+D\asymp W\gc R$ use \eqref{e:offspace} with
$R$ in place of $T$ and $W$ in the denominator. The bound in
this range is
\[
 C (W/T)^2T^{1+1/100}\sqrt{RT}\,(\sqrt R/W)^{16}.
\]
Summing the two geometric series and using $R\ge T^8$, we obtain
\Be\label{e:charged}
 \sum_{P\ {\rm in\ group}\ T}|\inn{\wt g_P}{\wt g_{P'}}|
          \lc R T^{-2}.
\Ee
Sum first in $T$ and then over the large parameters with their
weights $R$. This bounds all the scalar products between distinct
groups in one class by $C M_0$.

Within each group an initial cube of side $X$ meets at most
two dyadic radius intervals, since $X\le X_k\ll L$. Its squared
norm is bounded by twice the sum of the squared norms for these
intervals. Each dyadic interval belongs to a single group since
the endpoints are dyadic. Thus, using Cauchy--Schwarz for the
fixed number of classes, the within-group bound and
\eqref{e:charged} give exactly \eqref{e:globaltwo}.
This also explains why the local norms on the right of
\eqref{e:globaltwo} have been kept separate in $L$.
\end{proof}

\section{Proof of the distribution estimate}\label{s:combine}

\begin{proof}[Proof of Proposition~\ref{p:distribution}]
Let $0<\del<1$, $E=\lam^{2/3}$ and $V$ be as in the proposition.
Thus $1\le E\le V$. Fix $k$ so large that $2^{-k-1}<\del/4$.
By \eqref{e:recursion},
\Be\label{e:mk}
              m_k^*\le V^{\del/4} E^{-1/2}.
\Ee
Use $\sigma,c$ of Proposition~\ref{p:glue}, and take $B$ in
\eqref{e:scales} large enough that
\[
 U\le V\le X_1^\sigma,\qquad X_1^{-c}\le V^{-10}
\]
and $X_1$ exceeds the required fixed lower bound. This can be
done uniformly since $V\ge2$ and $X_1=V^{2B}$. Choose a dyadic
threshold $L_0=V^{B_0}$, with $B_0$ a fixed integer so large that
\Be\label{e:threshold}
 L_0\ge X_k^{20},\qquad L_0\ge 100 Z_k,\qquad
                         (D_k+Z_k)^{20}/L_0\le V^{-10}.
\Ee
All these choices precede the choice of the small losses in the
wave estimates.

For $L<L_0$ use \eqref{e:short} and H\"older's inequality in
the $O_{B_0}(\log(2V))$ possible scales. We obtain
\[
 \left\|\sum_{L<L_0}\sum_{P\in S_L}a_P F_P\right\|_{\pc}^{\pc}
 \lc_{\epsilon,B_0}(\log(2V))^{\pc-1}L_0^{\epsilon\pc}M
 \lc_\del V^\del M ,
\]
by choosing $\epsilon$ small. For the remaining parameters apply
Proposition~\ref{p:glue} to select the translated grid and the
common subset. The discarded terms cost at most $C V^{-10}M$
in $L_1$ by \eqref{e:tail}, \eqref{e:boundary} and
$\sum_{P\in S_L} r\le2L\#S_L$.

On the retained part of each $S_L$, apply
Proposition~\ref{p:iterate} with $\eps=\del/4$,
$\phi=\check\chi$ on $\R$ and coefficients
\Be\label{e:renormalize}
                   \alpha_P=a_P\sqrt{r/(2L)} .
\Ee
Use these same coefficients throughout the local construction.
The factors $b_i$ can depend on $L$. Split the angular amplitude
as
\[
 1=b_k+\sum_{i=1}^k(b_{i-1}-b_i).
\]
For a fixed $i$ let $h_P=a_P\chi(\rho)(b_{i-1}-b_i)(P,\om)$.
It satisfies $B_J(\sqrt{X_i},h_P)\lc1$ since
$\sqrt{X_i}=D_i$. By Plancherel in the one-dimensional radial
variable, for every cube $Q$ of side $X_i$,
\Be\label{e:plancherel}
 \left\|\sum_{P\in Q\cap\Pp'\cap S_L}g_P[h_P]\right\|_2^2
       =2L\|\HH_Q(\phi,b_{i-1}-b_i)\|_2^2 ,
\Ee
where $\HH_Q$ is formed on the retained part of this one interval
with coefficients \eqref{e:renormalize}. This follows from
$\sqrt{2L}\,\alpha_P=\sqrt r\,a_P$. Sum
\eqref{e:plancherel} over $Q,L$, using \eqref{e:remove}.
Proposition~\ref{p:glue} now gives an $L_2$ part of squared norm
at most $C_\del V^{\del/4}E M$ and an error of $L_1$ norm at
most $C_\del X_i^{-c}M$ in the physical variables. Sum these
bounds over the fixed number of steps, using Cauchy--Schwarz
for the squared norm.

It remains to estimate the part with $b_k$. Fix a cube $Q$ of
side $Z_k$ at one radius scale $L$ and let $y_0$ be the center
of its spatial square. By \eqref{e:comparison}, at
$x=y_0+s\nu$, $L/2\le s\le4L$, the main term of
$\sum_{P\in Q}a_P F_P[b_k(P,\cdot)]$ is exactly
\[
 c_+\sqrt{2L/s}\,\HH_Q(\phi,b_k)(\nu,s+y_0\cdot\nu).
\]
Since $dx=s\,ds\,d\nu$, its $L_1$ norm is bounded by
$CL\|\HH_Q(\phi,b_k)\|_1$. For each parameter the integrated
error on this region is at most $C(D_k+Z_k)^{20}$ by
\eqref{e:comparison}. The bound on its complement following
that formula costs no more. By \eqref{e:retain}, \eqref{e:mk}
and \eqref{e:threshold}, the total $L_1$ norm is at most
\[
 C_\del\big(V^{\del/4}m_k^*+V^{-10}\big)M
                       \lc_\del V^\del E^{-1/2} M .
\]
We have thus proved \eqref{e:splitgoal}. Use Chebyshev's inequality
for the three parts, since
$\lam^{-1}E^{-1/2}=\lam^{-2}E=\lam^{-4/3}$.
This proves \eqref{e:distribution}, and the argument of
Section~\ref{s:distribution} proves the half-wave assertion of
Theorem C.
\end{proof}

\section{Circular measures and the fixed annulus}\label{s:fixed}

\subsection{Completion of the proof of Theorem C}
We first explain why symbols depending on $r$ cause no difficulty.
By \eqref{e:stationary} with $b=1$, on any fixed positive compact
interval,
\[
 \wh\sig_r(\rho\om)
  =\sqrt{r/\rho}\sum_{\pm} e(\pm r\rho)\,a_\pm(r,\rho),
 \qquad
 \sup_{r\ge1}|\partial_\rho^j a_\pm(r,\rho)|\le C_j .
\]
Here we used $\wh\sig_r(\xi)=r\wh\sig_1(r\xi)$ and invariance under
reflection. In particular,
\Be\label{e:bessel}
                 |\wh\sig_r(\xi)|\lc r(1+r|\xi|)^{-1/2}
                      \qquad(r>0)
\Ee
by dilation and the trivial bound for small $r|\xi|$.

For each sign expand $\chi(\rho)a_\pm(r,\rho)$ in a Fourier
series on a fixed interval of length $M$ containing its support
in the interior, with positive left endpoint. Its coefficients
$d_{\pm,l}(r)$ are bounded by $C_N(1+|l|)^{-N}$ uniformly in
$r$, by integration by parts. Insert a real smooth cutoff $\chi_0$
equal to one on $\supp\chi$ and supported in that interval.
For the negative sign the $l$-th term in the sum of translated
measures is the multiplier $e(l|\xi|/M)$ applied to a sum as in
\eqref{e:discrete} with profile $\chi_0$ and coefficients
$c_P d_{-,l}(r)$. For the positive sign use the complex conjugates
of the atoms with real profile, since the Fourier transform of
$\overline{F_P}$ is $\overline{\wh F_P(-\xi)}$. The multiplier
can be cut off to a slightly larger annulus, on which four
derivatives cost $C(1+|l|)^4$. Its kernel has $L_1$ norm at most
this quantity, by integrating by parts in frequency. Use the
half-wave estimate and sum in $l$ with $N>6$. This proves the
second assertion of Theorem C.

\begin{corollary}\label{c:continuous}
For $1<p<4/3$ and $\chi\in\Coi((0,\infty))$ one has
\Be\label{e:sph}
 \left\|\int_0^\infty\int_{\R^2}
    h(y,r)(\check\chi*\sig_r)(\,\cdot-y)\dd y\dd r\right\|_p
 \lc_{p,\chi}\left(\int_0^\infty\int_{\R^2}|h(y,r)|^p
                                      \dd y\,r\dd r\right)^{1/p}.
\Ee
\end{corollary}

\begin{proof}
Take bounded compactly supported data. For $r\ge1$ write
$y=m+u$, $r=n+v$, with $m\in\Z^2$, $n\ge1$ integer,
$u\in[0,1)^2$, $v\in[0,1)$. For each $u,v$ the sum satisfies
Theorem C. Integrate by Minkowski and then use H\"older in
$(u,v)$ of total measure one. The resulting $p$-th power is
bounded by
\[
 C\int_{[0,1)^3}\sum_{m,n}(n+v)|h(m+u,n+v)|^p\dd u\dd v ,
\]
as required. For $r<1$ use Young's inequality and
$\|\check\chi*\sig_r\|_1\lc r$, followed by H\"older in $r\,dr$.
The extension follows by density.
\end{proof}

\begin{proof}[Proof of Theorem A]
For a radial function $H(x)=h_0(|x|)$ use polar coordinates and
apply \eqref{e:sph} to $h(y,r)=f(y)h_0(r)$. This gives
\Be\label{e:bilinear}
           \|P_\chi(H*f)\|_p\lc_{p,\chi}\|H\|_p\|f\|_p .
\Ee
First take bounded compactly supported $H,f$, then approximate
$H$ in $L_p$ and $f$ in $L_1\cap L_p$ for Schwartz $f$.
Young's inequality identifies the limit with the indicated
convolution. Take $H=K$ and choose $\chi$ equal to one on a
neighborhood of $[a,b]$. Since $P_\chi K=K$, this proves
\eqref{e:fixed}.

For the endpoint take $a<\rho_0<b$ and choose instead
$\chi\in\Coi((a,b))$ with $\chi(\rho_0)=1$. For $N>2$ set
\[
 H_N(x)=\ind_{\{1\le |x|\le N\}}|x|^{-3/2}e(-\rho_0|x|),
 \qquad K_N=P_\chi H_N .
\]
Then $K_N$ is Schwartz, since $\wh H_N$ is smooth, and
$\|K_N\|_{4/3}\lc(\log N)^{3/4}$. On the other hand,
\eqref{e:stationary} and polar integration give, for $|\xi_0|=\rho_0$,
\[
 \wh K_N(\xi_0)=\rho_0^{-1/2}
       \int_1^N\big(c_++c_-e(-2\rho_0 r)+O_{\rho_0}(r^{-1})\big)
                         \frac{dr}{r}
        =\rho_0^{-1/2}c_+\log N+O_{\rho_0}(1).
\]
The oscillating term is bounded by one integration by parts.
For any integrable kernel $K$ the convolution norm on $L_p$,
$1\le p<\infty$, dominates $|\wh K(\xi_0)|$. Indeed apply the
operator to $e(x\cdot\xi_0)g(x/L)$ with $g\in\Coi$ of norm one.
After modulation, rescaling and division of the norm by $L^{2/p}$,
the difference from $\wh K(\xi_0)g$ has norm bounded by
$\int |K(y)|\|g(\cdot-y/L)-g\|_p\dd y$, which tends to zero.
This proves failure at $4/3$. The same example has uniformly
bounded kernel norms for every $4/3<p<\infty$.
\end{proof}

\subsection{Measures on graphs}
We record a consequence for singular measures of centers. For a
locally finite complex measure $\mu$ in the plane put
\[
 \|\mu\|_{\mathcal M_p}
     =\left(\sum_{m\in\Z^2}|\mu|(m+[0,1)^2)^p\right)^{1/p}.
\]

\begin{corollary}\label{c:measure}
Under the assumptions of Theorem A,
\Be\label{e:measure}
                  \|K*\mu\|_p\lc_{p,a,b}\|K\|_p\|\mu\|_{\mathcal M_p}.
\Ee
The convolution is defined by completion from compactly supported
measures. In particular, for every measurable $\Gamma:\R\to\R$,
\[
 \left\|\int_\R K(\,\cdot-(u,\Gamma(u)))g(u)\dd u\right\|_p
        \lc_{p,a,b}\|K\|_p\|g\|_{L_p(\R)}.
\]
For $f$ supported where $|x_2-\Gamma(x_1)|\le w$, $w>0$, one has
\[
 \|K*f\|_p\lc_{p,a,b}\min(1,2w)^{1/p'}\|K\|_p\|f\|_p .
\]
\end{corollary}

\begin{proof}
Take $\mu$ of compact support and denote by $d_m$ the variation
in the unit square with index $m$. For each nonempty square use
the probability measure $d_m^{-1}|\mu|$ restricted to it and
write $d\mu=\alpha\,d|\mu|$. For an integrable radial
$H(x)=H_0(|x|)$ of compact support, write the part of
$P_\chi(H*\mu)$ with $r\ge1$ as an average of sums
\[
 \sum_{m:\,d_m>0}\sum_{n\ge1}
      d_m\alpha(y_m)H_0(n+v)
                 (\check\chi*\sig_{n+v})(\,\cdot-y_m).
\]
Here $n$ runs over the positive integers. Average over $v\in[0,1)$
and over the product of the indicated probabilities for $y_m$.
Divide $m$ into four classes according to the parities of its
coordinates. In one class the parameters are $1$-separated,
since different radii are separated by at least one and distinct
squares of the class are at distance at least one. Theorem C and
Jensen's inequality on the probability space bound the $p$-th
power of the norm by
\[
 C\sum_m d_m^p\int_1^\infty |H_0(r)|^p r\dd r .
\]
For $r<1$ use $\|\check\chi*\mu\|_p\lc\|(d_m)\|_{\ell_p}$.
Indeed on the square with index $j$ the convolution is bounded
by $C\sum_m(1+|j-m|)^{-4}d_m$, and the weights are summable.
The $L_1$ norm of $H$ on the unit disk is at most $C\|H\|_p$.
Approximate $K$ in $L_p$ by compactly supported radial
truncations, using $\chi=1$ near $[a,b]$, and then truncate
$\mu$ on increasing unions of squares. This gives \eqref{e:measure}.

For the graph, push forward $g(u)\,du$ by $u\mapsto(u,\Gamma(u))$.
The preimage of a unit square has length at most one, so
H\"older on the disjoint preimages gives
$\|\mu\|_{\mathcal M_p}\le\|g\|_p$. The integral is understood
by approximation for general $g\in L_p$. For the strip, the area
in each unit square is at most $\min(1,2w)$ by Fubini. Apply
the same argument to $f(x)\,dx$.
\end{proof}

\section{The general radial multiplier}\label{s:general}

We give the passage to Theorem B. This is a version of the
decomposition in \cite[Sections 6--8]{HNS}. For the estimate
outside a square we interpolate the circular measure inequality
with an $L_1$ bound using the area of an annulus. This allows
us to use square averages of the functions on which the operators act.

\subsection{An estimate outside a square}
Suppose first that $\psi$ is any Schwartz function on $\R^2$
with $\partial^\alpha\wh\psi(0)=0$ for $|\alpha|<4$. We claim
that for $1<p<4/3$,
\Be\label{e:sphpsi}
 \|\mathcal T h\|_p\lc_p\|h\|_{L_p(dy\,r\,dr)},\qquad
 \mathcal T h=\int_0^\infty\psi*\sig_r*h(\cdot,r)\dd r .
\Ee
To see this take a smooth annular profile $\chi$ equal to one on
$\supp\eta$. For $\chi_\lambda(\xi)=\chi(\xi/\lambda)$ the
constant in \eqref{e:sph} is bounded by
$C\lambda^{-2+2/p}$. Indeed
\[
 (\check\chi_\lambda*\sig_r)(x)
        =\lambda(\check\chi*\sig_{\lambda r})(\lambda x).
\]
The change of variables $(y,r)\mapsto(\lambda y,\lambda r)$
gives the factor $\lambda^{-2}$ in the integral. The dilation
in $x$ contributes $\lambda^{-2/p}$ to the $L_p$ norm, and
rescaling $h$ in $L_p(dy\,r\,dr)$ contributes $\lambda^{4/p}$.
Apply the Fourier multiplier with symbol
$\eta(\xi/\lambda)\wh\psi(\xi)$ to the resulting integral.
Its kernel has $L_1$ norm bounded by
$C\min(\lambda^4,\lambda^{-4})$, by estimating up to four
derivatives on the unit annulus after dilation. The estimate
near zero follows from the vanishing of $\wh\psi$, and at
infinity from rapid decay. Sum over $\lambda=2^k$.
For smooth compactly supported data the sum agrees with
$\mathcal T h$ by Fourier inversion, and density proves
\eqref{e:sphpsi}. Taking $h$ supported in $r\ge1$ gives the planar case of
\cite[Problem 10]{Problems}, where $\wh\psi$ vanishes near zero.
The vanishing condition just used also covers the cutoffs in
Hypothesis $\mathrm{Sph}(p,2)$ of \cite{HNS2}.

For the rest of this section choose a radial $\psi\in\Coi(\R^2)$
supported in the unit ball, satisfying this vanishing condition
and with $\wh\psi\ne0$ on $1/4\le|\xi|\le4$. For example
take the bi-Laplacian of a dilation of a smooth radial function
of integral one, with support sufficiently close to zero.

Let $\mathcal D_L$ denote the tiling of $\R^2$ by dyadic squares
of side $L\ge1$, $L$ dyadic. For $1\le p\le2$ write
\[
 \mathfrak A_{p,L}(g)=\left(\sum_{W\in\mathcal D_L}
       |W|\left(\frac{1}{|W|}\int_W|g|^2\right)^{p/2}\right)^{1/p}.
\]

\begin{lemma}\label{l:block}
For $1<p<4/3$ there is $\delta_p>0$ such that every radial
$H\in L_p(\R^2)$ supported in $|x|> L$ satisfies
\Be\label{e:block}
          \|\psi*H*g\|_p\lc_p L^{-\delta_p}
                          \|H\|_p\mathfrak A_{p,L}(g).
\Ee
Here $g$ can be any locally square integrable function with finite
right hand side. The operator is first defined on bounded
compactly supported data and then by completion.
\end{lemma}

\begin{proof}
Restrict \eqref{e:sphpsi} to $r>L$. Regard the data as functions
of $(W,r)$ with values in $L_2(W,dy/|W|)$, and give $(W,r)$
measure $|W|r\,dr$ with summation over $W$. Write
$b(W,r)=(|W|^{-1}\int_W|h(y,r)|^2\dd y)^{1/2}$.
Choose $p<p_1<4/3$. Since $p_1<2$, \eqref{e:sphpsi} gives
$\|\mathcal T h\|_{p_1}\lc\|b\|_{p_1}$.
For $r>L$, the convolution of $\psi*\sig_r$ with
$\ind_W h(\cdot,r)$ is supported in an annulus of area
$O(rL)$ about the center of $W$. By \eqref{e:bessel},
\[
 \|\wh\psi\,\wh\sig_r\|_\infty
       \lc\sqrt r\sup_{\xi\ne0}|\xi|^{-1/2}|\wh\psi(\xi)|
       \lc\sqrt r .
\]
Thus Cauchy--Schwarz and Plancherel give the $L_1$ bound for
this term
\[
 C(rL)^{1/2}\sqrt r\,|W|^{1/2} b(W,r)
               = C L^{-1/2} r|W| b(W,r).
\]
Sum over $W$ and integrate in $r$. Interpolating the two bounds gives
\[
 \|\mathcal T h\|_p\lc L^{-\delta_p}\|b\|_p,\qquad
 \delta_p=\frac{1/p-1/p_1}{2(1-1/p_1)}>0 .
\]

For completeness, if the $L_1,L_{p_1}$ constants are $A,B>0$,
split the data where $b>s\lambda$ and where $b\le s\lambda$.
Chebyshev's inequality at $\lambda/2$ for each part and integration
against $p\lambda^{p-1}d\lambda$ give, by reversing the order
of integration,
\[
 \|\mathcal T h\|_p^p
 \lc_p (A s^{1-p}+B^{p_1}s^{p_1-p})\|b\|_p^p .
\]
Take $s=(A/B^{p_1})^{1/(p_1-1)}$. This proves the claimed
interpolation also for these varying Hilbert spaces.
For $H(x)=H_0(|x|)$ take $h(y,r)=H_0(r)g(y)$. In this case
$\|b\|_p=(2\pi)^{-1/p}\|H\|_p\mathfrak A_{p,L}(g)$. This proves
\eqref{e:block}, first for truncated data and then by density.
\end{proof}

\subsection{Two square function bounds}
For a kernel $F$ put $F^{[k]}(x)=2^{2k}F(2^kx)$, and abbreviate
$\psi_k=\psi^{[k]}$. We will use
\Be\label{e:synth}
 \left\|\sum_k\psi_k*G_k\right\|_p
     \lc_p\left(\sum_k\|G_k\|_p^p\right)^{1/p},
                         \qquad 1\le p\le2 .
\Ee
For $p=1$ this follows by the triangle inequality. For $p=2$
use Plancherel, Cauchy--Schwarz and
$\sup_\xi\sum_k|\wh\psi(2^{-k}\xi)|^2<\infty$ by vanishing at
zero and decay at infinity. Interpolation on
$\Z\times\R^2$ as above gives \eqref{e:synth}.

Let $\beta$ be any fixed smooth function supported in a compact
annulus and put $f_k=\F^{-1}[\beta(2^{-k}\cdot)\wh f]$.
For each dyadic square $Q$ of side $2^{-k}$ let
$s_Q=(|Q|^{-1}\int_Q|f_k|^2)^{1/2}$. Then
\Be\label{e:square-averages}
 S(x)=\left(\sum_Q s_Q^2\ind_Q(x)\right)^{1/2},\qquad
                         \|S\|_p\lc_p\|f\|_p,\quad 1<p\le2 .
\Ee
We include the proof. The square function is bounded by the
Hilbert space norm of
\[
 \mathcal L f(x)=\{f_k(x+2^{-k}z)\}_{k\in\Z,\ z\in[-1,1]^2}
\]
with counting measure in $k$ and Lebesgue measure in $z$.
This follows by substituting $y=x+2^{-k}z$ on the square
containing $x$. Its $L_2$ bound follows from Plancherel and
the bounded overlap of the frequency annuli. The convolution
kernel has entries $2^{2k}\check\beta(2^kx+z)$. Its norm and
the norm of its gradient in this Hilbert space are bounded by
$C |x|^{-2}$ and $C |x|^{-3}$, respectively. For the derivative
of order $a=0,1$ sum
$C 2^{(2+a)k}(1+2^k|x|)^{-5}$, splitting at $2^k|x|=1$.

For $f\in L_1\cap L_2$ take maximal dyadic squares with
average of $|f|$ greater than $\lambda$. They are disjoint with
total area at most $\|f\|_1/\lambda$, and their averages of $|f|$
are at most $4\lambda$ by maximality. Replacing $f$ there by its
averages gives a function of squared $L_2$ norm at most
$4\lambda\|f\|_1$, by differentiation off the squares. Its image
satisfies the weak $L_1$ bound by the $L_2$ estimate. For each
remainder $b_Q$ supported in $Q$ with integral zero, subtract
the kernel at the center $x_Q$. The gradient bound gives
\[
 \int_{(5Q)^c}\|\mathcal L b_Q(x)\|_{\rm Hilbert}\dd x
 \lc \|b_Q\|_1\int_{|x-x_Q|\ge2\ell(Q)}
             \frac{\ell(Q)}{|x-x_Q|^3}\dd x\lc\|b_Q\|_1 .
\]
Since $\sum_Q\|b_Q\|_1\le2\|f\|_1$, this proves weak type $(1,1)$.
The sums of the remainders converge in $L_2$ by disjointness,
so the off-square estimate passes from finite sums by Fatou's
lemma. One can also first use finitely many $k$ and pass by
monotone convergence. Splitting at $|f|=\lambda$ and integrating the two
distribution bounds as in Lemma~\ref{l:block} now gives
\eqref{e:square-averages}.

\subsection{Proof of Theorem B}
Necessity for all positive dilations follows by applying the
operator with symbol $m(t\,\cdot)$ to $\check\eta$ and observing
that this operator is conjugate to $T_m$ by a dilation.
For sufficiency normalize $\mathcal B_p(m)=1$, the case of zero
being immediate from the partition of unity. Put
\[
 H_k=\F^{-1}[\eta\,m(2^k\cdot)],\qquad
 \beta=\frac{\chi_0}{\wh\psi^{\,2}},\qquad
 f_k=\F^{-1}[\beta(2^{-k}\cdot)\wh f],
\]
where $\chi_0$ is smooth, supported in $1/4<|\xi|<4$ and equal
to one on $\supp\eta$, and the quotient is extended by zero.
The $H_k$ are radial with $\|H_k\|_p\le1$. For Schwartz $f$
the sum to be estimated is
\Be\label{e:dyadic}
             \sum_k\psi_k*\psi_k*H_k^{[k]}*f_k .
\Ee
On the Fourier side the $k$-th term equals
$\eta(2^{-k}\xi)m(\xi)\wh f(\xi)$. We first estimate finite sums
in $k$ and finite collections of spatial squares for $f_k$, with
the square function \eqref{e:square-averages} formed from the original data.

Write $O_j=\{S>2^j\}$. Assign each square $Q$ with $s_Q>0$ to
the unique $j$ for which
\[
 |Q\cap O_j|>|Q|/2,\qquad |Q\cap O_{j+1}|\le |Q|/2.
\]
This is possible because $S\ge s_Q$ on $Q$ and $S$ is finite
almost everywhere. First take the maximal dyadic
squares $W^0$ satisfying the first inequality in place of $Q$.
They are disjoint and have total area at most $2|O_j|$.
Each assigned $Q$ is contained in one of them, since $|O_j|$
is finite. Let $O_j^*$ be the union of the open squares $200W^0$.
Then $|O_j^*|\lc|O_j|$ and $100Q\subset O_j^*$ for every assigned
$Q$. Use the Whitney decomposition consisting of the maximal
dyadic squares $W$ with $100W\subset O_j^*$, taking the closed
dilate in this condition. Denote this family by $\mathcal W_j$.
Each assigned square lies in one such $W$. Moreover
\[
 \sum_{W\in\mathcal W_j}|W|\lc|O_j|,\qquad
 \sum_{W\in\mathcal W_j}\ind_{10W}\lc1 .
\]
Indeed, for $x\in10W$, the distance from $x$ to the complement
of $O_j^*$ is comparable to $\ell(W)$. The lower bound uses
$100W\subset O_j^*$ and the upper bound follows by failure of
the inclusion for the dyadic parent. Thus the squares whose
tenfold dilates contain $x$ have comparable sides and are
disjoint, proving bounded overlap.

For $W\in\mathcal W_j$ let $a_{k,W,j}$ be the sum of $f_k\ind_Q$
over the selected squares of side $2^{-k}$ assigned to $j$
in $W$. We have
\Be\label{e:atomic}
 \sum_{W\in\mathcal W_j}\sum_k\|a_{k,W,j}\|_2^2
       \lc 2^{2j}|O_j|.
\Ee
In fact $s_Q^2|Q|\le 2s_Q^2|Q\setminus O_{j+1}|$.
Sum the latter quantities and integrate $2S^2$ on the union
of the $W$ outside $O_{j+1}$. Also
$\sum_j2^{jp}|O_j|\lc_p\|f\|_p^p$ by \eqref{e:square-averages}.

For each nonzero $a_{k,W,j}$ put $L=2^k\ell(W)\ge1$.
In this term of \eqref{e:dyadic} split $H_k$ at radius $L$
\emph{before} dilation. Write $H_{k,L}^{\,s}$ and $H_{k,L}^{\,l}$
for the restrictions to $|x|\le L$ and $|x|>L$.

\medskip
\noindent{\it The inner part.}
By \eqref{e:bessel} and H\"older, uniformly in $k,L$,
\Be\label{e:shortsymbol}
 \begin{split}
 |\wh\psi(\xi)\wh{H_{k,L}^{\,s}}(\xi)|
 &\lc |\wh\psi(\xi)|\|H_k\|_p
        \left(\int_0^\infty(1+r|\xi|)^{-p'/2} r\dd r\right)^{1/p'}\\
 &\lc_p|\wh\psi(\xi)|\,|\xi|^{-2/p'}\lc_p1\quad(\xi\ne0).
 \end{split}
\Ee
Here $p'>4$. For fixed $j,k$ the terms
\[
 \psi_k*(H_{k,L}^{\,s})^{[k]}*a_{k,W,j}
\]
are supported in $5W$ and have $L_2$ norm at most
$C\|a_{k,W,j}\|_2$ by \eqref{e:shortsymbol}. Indeed, the two
kernels have support radii at most $2^{-k}$ and $2^{-k}L=\ell(W)$.
Thus the squared norm after summing in $W$ is bounded by
$C\sum_W\|a_{k,W,j}\|_2^2$ by bounded overlap.
Let $U_j$ be the resulting inner sum at height $j$, including
the outer convolution by $\psi_k$ and summation in $k$.
It is supported in $\bigcup_{W\in\mathcal W_j}10W$.
By \eqref{e:synth} at $p=2$ and \eqref{e:atomic} we have
\[
 |\supp U_j|\lc |O_j|,\qquad \|U_j\|_2^2\lc 2^{2j}|O_j|.
\]
These bounds allow the sum in $j$. For $2^n$ as level, take the
union of the supports for $j>n$, and apply Chebyshev's inequality
to the sum for $j\le n$. For $0<\epsilon<2-p$,
Cauchy--Schwarz gives
\[
 \left|\left\{\left|\sum_j U_j\right|>2^n\right\}\right|
 \lc_\epsilon
 \sum_{j>n}|O_j|+
     \sum_{j\le n}2^{-(2-\epsilon)(n-j)}|O_j|.
\]
Indeed $(\sum_{j\le n}2^j |O_j|^{1/2})^2$ is at most
$C_\epsilon\sum_{j\le n}2^{\epsilon(n-j)}2^{2j}|O_j|$.
Multiply by $2^{np}$ and sum in $n$ to obtain
$\|\sum_j U_j\|_p^p\lc_p\sum_j2^{jp}|O_j|$.

\medskip
\noindent{\it The outer part.}
Fix $n\ge0$ and $L=2^n$. Write
\[
 a_{k,n}=\sum_j
       \sum_{\substack{W\in\mathcal W_j\\\ell(W)=2^{n-k}}}
                    a_{k,W,j}.
\]
For one $k$ the summands have disjoint supports up to null sets,
since a square $Q$ is assigned just once. Rescale
\eqref{e:block} by $x\mapsto2^kx$. With
$G_{k,n}=\psi_k*(H_{k,L}^{\,l})^{[k]}*a_{k,n}$ it gives
\[
 \|G_{k,n}\|_p^p\lc_p 2^{-n p\delta_p}
 \sum_{\ell(W)=2^{n-k}}|W|^{1-p/2}
                              \|\ind_W a_{k,n}\|_2^p .
\]
In fact the rescaled function is $a_{k,n}(2^{-k}\cdot)$.
The factor $2^{2k}$ in the rescaled square areas cancels the
Jacobian $2^{-2k}$ in the integral for $\|G_{k,n}\|_p^p$.
Use \eqref{e:synth} and
$(\sum b_j)^{p/2}\le\sum b_j^{p/2}$ for $b_j\ge0$.
The bound for $\|\sum_k\psi_k*G_{k,n}\|_p^p$ becomes
\[
 C_p 2^{-n p\delta_p}
 \sum_j\sum_{W\in\mathcal W_j}|W|^{1-p/2}
                           \|a_{k(W),W,j}\|_2^p ,
 \qquad k(W)=n-\log_2\ell(W).
\]
For a fixed $j$ each $W$ occurs with only this one index.
By H\"older and \eqref{e:atomic} the inner sum is at most
\[
 \left(\sum_W|W|\right)^{1-p/2}
 \left(\sum_{W,k}\|a_{k,W,j}\|_2^2\right)^{p/2}
      \lc 2^{jp}|O_j|.
\]
Take $p$-th roots and sum the convergent series
$\sum_{n\ge0}2^{-n\delta_p}$. This bounds the outer part
by $C_p\|f\|_p$.

The bounds are uniform in the finite selections. For finitely
many $k$ let the squares exhaust the plane. The truncated $f_k$
converge in $L_1$ since $f_k$ are Schwartz. The kernels in
\eqref{e:dyadic} belong to $L_p$, so Young's inequality gives
convergence in $L_p$. Now sum over $|k|\le N$ and let $N$
tend to infinity. By bounded overlap, boundedness of $m$ and
the partition of unity the sums converge in $L_2$ to $T_m f$.
Fatou's lemma on a subsequence and density prove \eqref{e:global}.
The assertion for all positive dilations follows from necessity
and the inclusion of the dyadic scales.
\hfill$\square$

\section{Two equivalent tests}\label{s:one-dimensional}

\subsection{Testing on the dilates of one function}
For any nonzero Schwartz function $g$ a change of variables gives
\[
 t^{2/p}\|T_m[g(t\,\cdot)]\|_p
       =\|\F^{-1}[m(t\,\cdot)\wh g]\|_p .
\]
Denote the supremum of these quantities by $A_g$. Clearly
$A_g\le\|T_m\|_{L_p\to L_p}\|g\|_p$.
For the reverse inequality, $\wh g$ is nonzero in some ball
away from zero. Rotations and dilations of this ball cover
$\R^2\setminus\{0\}$. By compactness and a smooth partition of
unity we can write
\[
 \eta(\xi)=\sum_{j=1}^M a_j(\xi)\wh g(u_j O_j\xi)
\]
with $a_j\in\Coi(\R^2\setminus\{0\})$, $u_j>0$ and $O_j$ rotations.
Indeed, on each piece divide by the nonvanishing factor. By
radiality $m(2^k\xi)=m((2^k/u_j)u_j O_j\xi)$. Thus
\[
 \|\F^{-1}[\eta\,m(2^k\cdot)]\|_p
   \le\sum_{j=1}^M\|\check a_j\|_1\,u_j^{-2+2/p} A_g .
\]
Here we used rotation invariance and the dilation of the inverse
transform in two variables. Theorem B proves \eqref{e:alltests}.
For radial $g$ every test function in that formula is radial.
The reverse comparison of the restricted norm with the full norm
is immediate.

\subsection{A test on the real line}
We finish with the proof of \eqref{e:test}. This comparison is
related to the Hankel multiplier criteria of \cite{GS} and
\cite[Corollary 1.4]{HNS2}. We give a direct argument to keep
track of the weight.

Fix $0<a<b<\infty$ and take a bounded function $v$ on $\R$
supported in $[a,b]$. Write
\[
 k=\F_\R^{-1}v,\qquad K=\F_{\R^2}^{-1}[v(|\cdot|)],\qquad
 w(s)=(1+|s|)^{1/p-1/2}.
\]
For $1<p<4/3$ we claim
\Be\label{e:hankel}
       \|K\|_{L_p(\R^2)}\asymp_{p,a,b}\|wk\|_{L_p(\R)} .
\Ee
To see this put $W_N(s)=(1+|s|)^{-N}$. By
\eqref{e:stationary}, for $r\ge0$ and $\rho$ in a slightly
larger compact positive interval we can write
\[
 \wh\sig_1(r\rho e_1)
   =(1+r)^{-1/2}\sum_{\pm} e(\pm r\rho)b_\pm(r,\rho),
 \qquad |\partial_\rho^j b_\pm(r,\rho)|\le C_j .
\]
Here $e_1=(1,0)$ in the plane. For $r\le1$ use just one term
and absorb the exponential in its coefficient. Multiplying
$b_\pm$ by a smooth cutoff equal to one on $[a,b]$, with or
without the factor $\rho$, gives one-dimensional inverse
transforms bounded by $C_N W_N$ uniformly in $r$.

By the polar inversion formula for $K$, with $K(r)$ denoting
its radial value,
\[
 |K(r)|\lc_N (1+r)^{-1/2}\sum_\pm (W_N*|k|)(\pm r).
\]
Indeed the multiplier in the integral defining each term is
$v(\rho)\rho b_\pm(r,\rho)$ with the cutoff just described.
Use $r^{1/p}(1+r)^{-1/2}\le w(r)$ and
$w(s)\le w(s-u)w(u)$. Young's inequality with the integrable
kernel $w W_N$, $N\ge4$, gives the upper bound for $\|K\|_p$
in \eqref{e:hankel}.

Conversely, if $K\in L_p$, then for almost every $\rho$ in the
larger interval we have
\[
 v(\rho)=\int_0^\infty K(r)\wh\sig_1(r\rho e_1)r\dd r .
\]
Indeed the integral converges uniformly there by H\"older and
$p'>4$, since $(1+r)^{-1/2}\in L_{p'}(r\,dr)$. Truncating $K$
on disks and passing to the limit in distributions identifies it
with $v$. Multiply by the same cutoff and take the inverse
transform in $\rho$. We obtain
\[
 |k(s)|\lc_N\sum_\pm\int_0^\infty
       |K(r)|\,r(1+r)^{-1/2} W_N(s\mp r)\dd r.
\]
Since $r(1+r)^{-1/2}w(r)\le r^{1/p}$, the same convolution
argument gives the other inequality in \eqref{e:hankel}.

Now take the radial Schwartz function $g$ whose transform is
$\varphi(|\xi|)$, and apply \eqref{e:hankel} to
$v(\rho)=\varphi(\rho)m_0(t\rho)$, extended by zero to the
negative half-line. The constants are uniform in $t$. Since
$w(s)^p=(1+|s|)^{1-p/2}$, \eqref{e:alltests} gives \eqref{e:test}.

\section{Lorentz space estimates}\label{s:lorentz}

We give the extension to Lorentz spaces. In view of
\eqref{e:sphpsi} one could apply \cite[Corollary 1.4]{HNS2}.
We include the argument, since the changes in the proof of
Theorem B are short and explain which measure occurs in the
one-dimensional condition.

On a measure space with measure $\mu$ put
\[
 D_F(t)=t^p\mu\{x:|F(x)|>t\},\qquad
 \|F\|_{L_{p,q}(\mu)}^p=\|D_F\|_{L_{q/p}(dt/t)},\qquad t>0 .
\]
This fixes the normalization of the Lorentz quasi-norm. In
particular $\|F\|_{p,p}^p=p^{-1}\|F\|_p^p$ and $q=\infty$
gives the usual weak $L_p$ quasi-norm. For vector-valued $F$ we
use its pointwise norm.

\begin{theorem}\label{t:lorentz}
Suppose $1<p<4/3$, $p\le q\le\infty$ and $m$ is a bounded
measurable radial function on $\R^2$. For $\eta,g,\varphi$ as
in the introduction we have
\Be\label{e:lorentz}
 \begin{split}
 \|T_m\|_{L_p\to L_{p,q}}
 &\asymp\sup_{k\in\Z}
      \|\F^{-1}[\eta\,m(2^k\cdot)]\|_{L_{p,q}(\R^2)}\\
 &\asymp\sup_{t>0}t^{2/p}\|T_m[g(t\,\cdot)]\|_{L_{p,q}(\R^2)}\\
 &\asymp\sup_{t>0}
  \left\|\frac{\kappa_t(s)}{(1+|s|)^{1/2}}\right\|_
                                  {L_{p,q}(\R,(1+|s|)\,ds)} .
 \end{split}
\Ee
The constants can depend on $p,q$ and the test functions.
For $0<q<p$ the only bounded symbol giving a bounded operator
from $L_p$ to $L_{p,q}$ is zero almost everywhere.
\end{theorem}

\begin{proof}
Assume first $q\ge p$. We record some elementary consequences
of the definition. For $t/2<s<t$ we have
$D_F(s)\ge2^{-p}D_F(t)$. Thus
$\|F\|_{p,\infty}\lc\|F\|_{p,q}\lc\|F\|_p$, the second inequality
following by bounding the $L_{q/p}$ norm by interpolation between
the integral and supremum. On a disjoint union of spaces,
\Be\label{e:disjointlorentz}
 \|F\|_{p,q}^p\le\sum_i\|F_i\|_{p,q}^p
\Ee
where $F_i$ are the restrictions. Indeed $D_F=\sum_i D_{F_i}$,
so this is Minkowski's inequality in $L_{q/p}$. More generally,
for functions $F_i$ on the same space and $c_i>0$ with
$\sum_i c_i\le1$,
\Be\label{e:sumlorentz}
 \left\|\sum_i F_i\right\|_{p,q}^p
     \le\sum_i c_i^{-p}\|F_i\|_{p,q}^p
\Ee
for finite sums. Use the union of the sets $|F_i|>c_i t$,
then the invariance of $dt/t$ under dilations. All these
quasi-norm bounds pass to almost everywhere limits by Fatou's
lemma applied first to the level sets and then in $t$.

\medskip
\noindent{\it Interpolation.}
Suppose that a linear map $\mathcal A$ has bounds $A,B$ on
$L_1,L_u$, respectively, between two measure spaces,
$1<p<u<\infty$. The function $F$ may be vector-valued. Put $b=|F|$.
Splitting $F$ at $b=st$ as in Lemma~\ref{l:block}, we have
\[
 D_{\mathcal A F}(2t)
 \lc A t^{p-1}\int_{\{b>st\}} b
       +B^u t^{p-u}\int_{\{b\le st\}} b^u .
\]
Divide the first domain into $2^jst<b\le 2^{j+1}st$, $j\ge0$,
and the second into the analogous intervals with $j<0$.
The resulting bound is
\[
 C A s^{1-p}\sum_{j\ge0}2^{j(1-p)}D_b(2^jst)
 + C_u B^u s^{u-p}\sum_{j<0}2^{j(u-p)}D_b(2^jst).
\]
Taking the $L_{q/p}(dt/t)$ norm and choosing
$s=(A/B^u)^{1/(u-1)}$ gives
\Be\label{e:interp-lorentz}
 \|\mathcal A F\|_{p,q}
 \lc_{p,u} A^\theta B^{1-\theta}\|b\|_{p,q},
 \qquad \theta=\frac{1/p-1/u}{1-1/u}.
\Ee
It suffices first to use positive bounds and bounded data of
finite support. For $b\in L_{p,q}$ the portion above any positive
threshold belongs to $L_1$ and the portion below belongs to
$L_u$, by the two geometric series and the weak $L_p$ bound.
Thus the same proof works for the map defined on $L_1+L_u$
when the two extensions agree on the intersection.

\medskip
\noindent{\it The dyadic test.}
Necessity follows as in Theorem B. We prove sufficiency under
the normalization $\sup_k\|H_k\|_{p,q}\le1$, using the notation
of Section~\ref{s:general}. We need the elementary inequality
\Be\label{e:ringweak}
 \int_{\R^2}|H(x)|(1+a|x|)^{-1/2}\dd x
         \lc_p a^{-2/p'}\|H\|_{p,\infty},\qquad a>0 .
\Ee
In fact integrating
$\min(|E|,t^{-p}\|H\|_{p,\infty}^p)$ over $t>0$ gives
$\int_E|H|\lc_p |E|^{1/p'}\|H\|_{p,\infty}$.
Apply this on $|x|\le a^{-1}$ and
$2^j<a|x|\le2^{j+1}$, $j\ge0$. The series converges since
$2/p'-1/2<0$. In particular the last bound in
\eqref{e:shortsymbol} holds with $\|H_k\|_{p,\infty}$ in
place of $\|H_k\|_p$, by \eqref{e:bessel} and \eqref{e:ringweak}.
The proof for the inner part in Section~\ref{s:general} now
gives the same strong $L_p$ bound and hence the desired Lorentz
bound.

For the outer part we claim that for radial $H$ supported in
$|x|>L$,
\Be\label{e:longlorentz}
 \|\psi*H*g\|_{p,q}\lc_p L^{-\delta_p}
                             \|H\|_{p,q}\mathfrak A_{p,L}(g).
\Ee
Here $\mathfrak A_{p,L}(g)$ on the right denotes the square average norm
of Section~\ref{s:general}. To avoid any issue of convergence
take bounded truncated data first. Use \eqref{e:interp-lorentz}
in the proof of Lemma~\ref{l:block} with $u=p_1$, $A=C L^{-1/2}$
and $B=C_{p_1}$. Then $\theta/2=\delta_p$.
For $h(y,r)=H_0(r)g(y)$ on a square $W$ the Hilbert space norm
of $h$ is $|H_0(r)|$ times the square average of $g$ on $W$.
By \eqref{e:disjointlorentz} in $W$, its $L_{p,q}$ quasi-norm
with measure $|W|r\,dr$ and summation over $W$ is at most
\[
 (2\pi)^{-1/p}\|H\|_{p,q}
 \left(\sum_W |W|\left(\frac1{|W|}\int_W |g|^2\right)^{p/2}
                          \right)^{1/p}.
\]
This proves \eqref{e:longlorentz}. In the application $H$ also
belongs to $L_2$, as each $H_k$ does by Plancherel. When $g$ is
formed using finitely many squares, it is bounded and compactly supported.
We may therefore remove the truncation of $H$ in $L_2$ by
Young's inequality and pass to a subsequence almost everywhere.

By \eqref{e:interp-lorentz} with $u=2$ on $\Z\times\R^2$,
the synthesis operator in \eqref{e:synth} maps $L_{p,q}$ to
$L_{p,q}(\R^2)$. Using \eqref{e:disjointlorentz} in $k$ gives
\[
 \left\|\sum_k\psi_k*G_{k,n}\right\|_{p,q}^p
       \lc_p \sum_k\|G_{k,n}\|_{p,q}^p .
\]
Apply \eqref{e:longlorentz} at $L=2^n$ after dilation.
The right hand side is at most
\[
 C_p 2^{-np\delta_p}
   \sum_j\sum_{W\in\mathcal W_j}
          |W|^{1-p/2}\|a_{n-\log_2\ell(W),W,j}\|_2^p
 \lc_p 2^{-np\delta_p}\|f\|_p^p .
\]
The first inequality uses the disjointness of the selected squares
for fixed $k$ and the second is exactly the application of
\eqref{e:atomic} in the outer sum. Take $c_n$ proportional to
$2^{-n\delta_p/2}$ with sum one in \eqref{e:sumlorentz}.
This completes the estimate for finite selections. Use
\eqref{e:sumlorentz} also for the sum of the two parts.

With $k$ in a finite set the spatial truncations can be removed
in $L_2$ since $H_k\in L_2$ and $f_k$ is Schwartz. The limit
in $k$ is again taken in $L_2$. Use Fatou's lemma along
subsequences in both cases. To extend from Schwartz functions,
approximate in $L_p$. By the weak bound the images are Cauchy
in measure. A subsequence with consecutive differences exceeding
$2^{-j}$ only on sets of summable measures converges almost
everywhere, giving the asserted bound by Fatou's lemma.
Uniqueness of the limit in measure gives a linear extension.

\medskip
\noindent{\it The two other tests.}
Convolution with an integrable function has an $L_{p,q}$ bound
by \eqref{e:interp-lorentz} with $u=2$ and Young's inequality.
The finite partition in Section~\ref{s:one-dimensional} thus
gives the second test, using \eqref{e:sumlorentz} for the finite
sum and the usual $L_p$ scaling, which is immediate from $D_F$.

For the last test use $v,k,K$ of \eqref{e:hankel}. If $K$ is
only in weak $L_p$, its radial Fourier integral still converges
absolutely and uniformly on compact frequency intervals away
from zero by \eqref{e:ringweak}. The truncation argument there
remains valid. Set $d\mu(s)=(1+|s|)\,ds$, $d\nu(r)=r\,dr$ on
$\R$ and $(0,\infty)$, respectively. The two pointwise estimates
in Section~\ref{s:one-dimensional} bound $|K|$ in terms of
$|k(s)|(1+|s|)^{-1/2}$ and conversely, by the same positive
kernel
\[
 P(r,s)=\frac{W_N(r-s)+W_N(r+s)}{\sqrt{(1+r)(1+|s|)}} .
\]
One integrates in $d\mu$ in the first estimate and in $d\nu$
in the second. For $N\ge4$ we have
\[
 \sup_r\int P(r,s)\dd\mu(s)+\sup_s\int P(r,s)\dd\nu(r)
     \lc \int_\R (1+|u|)^{1/2}W_N(u)\dd u<\infty .
\]
Here we used $1+|s|\le(1+r)(1+|s\pm r|)$ and
$1+r\le(1+|s|)(1+|s\pm r|)$. Thus both operators are bounded on
$L_1$ and $L_2$ for their respective measures. For $L_2$ apply
Cauchy--Schwarz under the integral and then use the other
integral bound. Apply \eqref{e:interp-lorentz} in both directions
and use the radial test $g$ of Section~\ref{s:one-dimensional}.
This proves \eqref{e:lorentz}.

\medskip
\noindent{\it The range of $q$.}
Suppose $m$ is nonzero on a set of positive measure. There is
$f\in\Coi(\R^2)$ with $T_m f\ne0$, by $L_2$ density. Since
$m\wh f$ is integrable, $T_m f$ is continuous, tends to zero
at infinity and has modulus at least $a>0$ on some ball $B$.
For $1\le j\le M$ take $2^j$ translates of $2^{-j/p}f$.
Write $F$ for the sum of these translates. Choose the translations
so far apart that their supports are disjoint, the translates of
$B$ are disjoint, and on each translated ball the sum of the moduli
of the terms in $T_mF$ from all the other translates is at most
$a2^{-M/p}/2$. This is possible since there are finitely many
terms and $T_m f$ tends to zero at infinity. Disjointness of
the supports gives $\|F\|_p=M^{1/p}\|f\|_p$. On the $2^j$
balls in the $j$-th collection we have $|T_m F|\ge a2^{-j/p}/2$.
For $a2^{-(j+1)/p}/2<t<a2^{-j/p}/2$ the distribution quantity
$D_{T_m F}(t)$ is at least $2^{-p-1}a^p|B|$.
These intervals are disjoint and have equal logarithmic length.
Thus $\|T_m F\|_{p,q}\ge c M^{1/q}$, which rules out
$q<p$ by letting $M$ tend to infinity.
\end{proof}

\begin{remark}\label{r:limiting}
At $p_0=4/3$ even a bound into weak $L_{p_0}$ cannot hold with
the $L_{p_0,q}$ norm of the kernel on the right for any $q>1$.
Indeed for the example in the proof of Theorem A,
\[
 \|K_N\|_{p_0,q}\lc_q\|H_N\|_{p_0,q}
             \lc_q(\log N)^{1/q},\qquad 1<q\le\infty ,
\]
where $1/\infty=0$. For the second inequality use
$|\{|H_N|>t\}|\le C\min(N^2,t^{-4/3})$ for $0<t<1$ and zero
otherwise. For the first, $\check\chi$ is Schwartz. To see the
convolution bound also when $q<p_0$, put $a=q/p_0<1$.
In the proof of \eqref{e:interp-lorentz} replace Minkowski's
inequality for the two series by $(\sum b_j)^a\le\sum b_j^a$
for $b_j\ge0$. The two geometric series are still summable
after taking the power $a$. On the other hand the test with
modulated dilates in Theorem A gives a weak operator norm at
least $c|\wh K_N(\xi_0)|\gc\log N$ for large $N$. In fact take
an almost everywhere convergent subsequence of the rescaled
convolutions and apply Fatou's lemma to their level sets.
\end{remark}

\subsection{A logarithmic factor at the critical index}
As an illustration we determine exactly which logarithmic factors
give a prescribed Lorentz estimate.

\begin{corollary}\label{c:logbr}
Let $1<p<4/3$, $\alpha=2/p-3/2$, and $b\in\R$. Put
\[
 m_b(\xi)=(1-|\xi|^2)^\alpha
     \left(\log\frac{e}{1-|\xi|^2}\right)^{-b}
          \quad (|\xi|<1),\qquad m_b(\xi)=0\quad (|\xi|\ge1).
\]
Here $e$ is the base of the natural logarithm. For $p\le q<\infty$,
$T_{m_b}$ maps $L_p$ to $L_{p,q}$ if and only if $b>1/q$.
It is of weak type $(p,p)$ if and only if $b\ge0$.
\end{corollary}

For $b=0$ the weak bound is the planar critical estimate of
Seeger \cite{SBR} in the range $1<p<4/3$.

\begin{proof}
Take a real $\varphi\in\Coi((1/2,2))$ with $\varphi(1)=1$.
The functions $\kappa_t$ of \eqref{e:test} vanish for $t\ge2$
and decrease rapidly in $s$, uniformly for $0<t\le1/4$,
by integration by parts. For $1/4\le t\le2$ we show
\Be\label{e:logasymptotic}
 \kappa_t(s)=e(s/t)s^{-1-\alpha}(\log s)^{-b}
   \left((2t)^\alpha\varphi(1/t)
       \frac{\Gamma(1+\alpha)}{(2\pi i)^{1+\alpha}}+o(1)\right)
 \qquad (s\to+\infty)
\Ee
uniformly in $t$. We use the principal power in this formula.
The estimate for negative $s$ follows by conjugation.

Set $u=1/t-\rho$. Near $u=0$ we have
$1-t^2\rho^2=u\,c_t(u)$ where $c_t(u)=t(2-tu)$.
Take a fixed smooth cutoff equal to one near zero and supported
where $0\le u\le u_0$ on the positive half-line, with $u_0$
small. After removal of $e(s/t)$ the integral near zero has
phase $e(-su)$ and amplitude
\[
 F_t(u)=u^\alpha a_t(u)
             \left(\log\frac{e}{u c_t(u)}\right)^{-b},
\]
where $a_t$ is the product of the cutoff, $\varphi(1/t-u)$
and $c_t(u)^\alpha$. The functions $c_t$ are bounded above and
below by positive constants there. All fixed order derivatives
of $a_t,c_t$ are uniformly bounded. The remaining integral is
$O_N(s^{-N})$ since it has a smooth compactly supported amplitude
with uniform derivative bounds. For $0<u\le u_0$, $0\le j\le2$,
the product rule gives
\[
 |F_t^{(j)}(u)|\lc u^{\alpha-j}(\log(1/u))^{-b}.
\]

Let $\zeta$ be smooth on $[0,\infty)$, one on $[0,1]$ and zero
on $[2,\infty)$. Insert $\zeta(su/B)$, first with $B\ge2$
fixed. Multiply this part by $s^{1+\alpha}(\log s)^b$ and put
$v=su$. Its difference from
\[
 a_t(0)\int_0^\infty e(-v)v^\alpha\zeta(v/B)\dd v
\]
tends to zero uniformly in $t$. In fact, the ratio of
$\log(e s/(v c_t(v/s)))$ to $\log s$ tends to one uniformly
in $t$ for each $v>0$. The rescaled integrands are dominated by
$C_B v^\alpha(1+|\log v|)^{|b|}$ on $(0,2B]$.

On the complementary part two integrations by parts give a bound
\[
 C s^{-2}(B/s)^{\alpha-1}(\log(s/B))^{-b}
\]
before normalization, for $s/B$ sufficiently large.
For the derivatives falling on the cutoff use $u\asymp B/s$.
For the other terms integrate
$u^{\alpha-2}(\log(1/u))^{-b}$ from $B/s$ to $u_0$.
The claimed bound for this integral follows by differentiating
$u^{\alpha-1}(\log(1/u))^{-b}$, since $\alpha<1$, decreasing
$u_0$ if necessary. Thus the normalized remainder has limit
superior at most $C B^{\alpha-1}$.

Finally the integral with $\zeta(v/B)$ tends, as $B$ tends to
infinity, to $\Gamma(1+\alpha)(2\pi i)^{-1-\alpha}$.
Indeed insert $\exp(-\epsilon v)$ with $\epsilon>0$.
Without the cutoff the integral is
$\Gamma(1+\alpha)(\epsilon+2\pi i)^{-1-\alpha}$ by the gamma
integral, first for positive real argument and then by analyticity
in the right half-plane. The part with $1-\zeta(v/B)$ is bounded
by $C B^{\alpha-1}$ uniformly in $\epsilon$, by two integrations
by parts and $\epsilon^j\exp(-\epsilon v)\lc_j v^{-j}$.
Let $\epsilon$ tend to zero and then $B$ to infinity.
This proves \eqref{e:logasymptotic}.

Since $3/2+\alpha=2/p$, for large $|s|$ the test function in
the last line of \eqref{e:lorentz} is bounded in modulus by
\[
 C |s|^{-2/p}(\log |s|)^{-b}.
\]
At $t=1$ it is bounded below by a positive constant times the
same expression. On bounded intervals all tests are uniformly
bounded. To calculate the Lorentz quasi-norm put
$\lambda=x^{-2/p}(\log x)^{-b}$ for large $x$. This is eventually
decreasing and $|d\lambda|/\lambda\asymp dx/x$. The measure
$(1+|s|)\,ds$ of the corresponding superlevel set of the model
tail is comparable to $x^2$. Hence for finite $q$ the integral
to be tested at infinity is
$\int^\infty(\log x)^{-bq}\,dx/x$, and for $q=\infty$ the
condition is boundedness of $(\log x)^{-b}$ there.
The assertion follows from \eqref{e:lorentz}.
\end{proof}

\section*{Acknowledgement}
During the preparation of the manuscript,
the author used ChatGPT for assistance. The author takes responsibility for the mathematical arguments and the final content of the paper.


\begin{thebibliography}{99}
\bibitem{BD}
J. Bourgain and C. Demeter,
\href{https://doi.org/10.4007/annals.2015.182.1.9}
{The proof of the $l^2$ decoupling conjecture},
{\it Ann. of Math.} (2) {\bf 182} (2015), 351--389.

\bibitem{Cl}
L. Cladek,
\href{https://doi.org/10.2140/apde.2018.11.467}
{Radial Fourier multipliers in $\R^3$ and $\R^4$},
{\it Anal. PDE} {\bf 11} (2018), 467--498.

\bibitem{GGGHMW}
S. Gan, S. Guo, L. Guth, T. L. J. Harris, D. Maldague and H. Wang,
\href{https://doi.org/10.1353/ajm.2026.a997135}
{On restricted projections to planes in $\R^3$},
{\it Amer. J. Math.} {\bf 148} (2026), 915--960.

\bibitem{GS}
G. Garrig\'os and A. Seeger,
\href{https://doi.org/10.1007/s00208-008-0221-8}
{Characterizations of Hankel multipliers},
{\it Math. Ann.} {\bf 342} (2008), 31--68.

\bibitem{Problems}
L. Grafakos, D. Oliveira e Silva, M. Pramanik, A. Seeger and
B. Stovall,
\href{https://arxiv.org/abs/1701.06637}
{Some problems in harmonic analysis},
arXiv:1701.06637, 2017.

\bibitem{GWZ}
L. Guth, H. Wang and R. Zhang,
\href{https://doi.org/10.4007/annals.2020.192.2.6}
{A sharp square function estimate for the cone in $\R^3$},
{\it Ann. of Math.} (2) {\bf 192} (2020), 551--581.

\bibitem{HNS}
Y. Heo, F. Nazarov and A. Seeger,
\href{https://doi.org/10.1007/s11511-011-0059-x}
{Radial Fourier multipliers in high dimensions},
{\it Acta Math.} {\bf 206} (2011), 55--92.

\bibitem{HNS2}
Y. Heo, F. Nazarov and A. Seeger,
\href{https://doi.org/10.1007/s12220-010-9171-y}
{On radial and conical Fourier multipliers},
{\it J. Geom. Anal.} {\bf 21} (2011), 96--117.

\bibitem{MO}
D. Maldague and A. Ortiz,
\href{https://arxiv.org/abs/2504.14118}
{Tangency counting for well-spaced circles},
preprint, arXiv:2504.14118.

\bibitem{SBR}
A. Seeger,
\href{https://doi.org/10.2140/pjm.1996.174.543}
{Endpoint inequalities for Bochner--Riesz multipliers in the plane},
{\it Pacific J. Math.} {\bf 174} (1996), 543--553.

\bibitem{Seeger}
A. Seeger,
\href{https://people.math.wisc.edu/~aseeger/papers/trest-padova.pdf}
{Notes on radial and quasiradial Fourier multipliers},
lecture notes, Padova, 2018.

\end{thebibliography}
\end{document}